\documentclass[a4paper,11pt]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[hidelinks]{hyperref}
\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cm.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/cmextra.map}\pdfmapfile{+/usr/share/texlive/texmf-dist/fonts/map/dvips/amsfonts/symbols.map}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{question}{Research question}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}

\newcommand{\rank}{\operatorname{rank}}

\title{Operator Systems, Matricial Order and Quantum Events:\\Structural Theory, Reconstruction and Local-to-Global Comparison}
\author{Joaquim Reizi Higuchi\\\small The Open University of Japan, School of Graduate Studies,\\\small Natural and Environmental Sciences, Chiba, Japan\\\small \href{https://orcid.org/0009-0006-1392-3770}{ORCID: 0009-0006-1392-3770}}
\date{25 December 2026 (expanded survey version 0.6.2)}
\begin{document}
\maketitle
\begin{abstract}
Operator systems provide the matricially ordered linear language linking quantum effects, C*-algebras and noncommutative probability. We survey their axioms, concrete realization, envelopes, quotients, coproducts, extensions, classification, nuclearity, tensor products and matrix convex duality, and distinguish scalar-order, complete-order, sharp-event and multiplicative reconstruction. The source base covers one hundred specialist primary papers, including recent negative results on the Smith--Ward and hyperrigidity problems and concrete positive boundary cases. We explain exact finite-carrier tree amalgamation and finite-matrix tests, and develop a structured comparison of recent unpublished reconstruction and gluing results: the scalar information visible in two-projection angle spectra, level-two detection and dimension-six minimum, faithful coherent-moment reconstruction and finite flat stopping, and edge-wise semidefinite versus global Gram criteria for binary Pauli charts. The latter identify the first strict separation on five binary vertex contexts between ordinary complete-order gluing and sharp C*-gluing. General orthomodular and arbitrary-interface embedding problems are not claimed solved. The three-mark finite-level obstruction and a finite-source sharp compression theorem clarify the scope of the remaining questions. Six residual research questions specify the genuinely stronger hypotheses and unresolved generality.
\end{abstract}
\tableofcontents
\section{Introduction and the architecture of the subject}
The term operator system describes a linear language in which positivity at every matrix level is primitive and multiplication is not. This distinction provides a precise model for the transition from the logic of experimental propositions to quantitative quantum theory. An orthocomplemented lattice of projections remembers order and complements; an effect interval remembers scalar convex combinations; an operator system remembers tensor-amplified positivity; a generated C*-algebra remembers multiplication. None of these reductions can be silently inverted. The purpose of this survey is to organize the mathematical results underlying these transitions, particularly finite-dimensional reconstruction, extensions and amalgamation, and the boundaries of effective testing.
We use a complex, unital convention unless marked otherwise. The historical background of quantum structures is described in \cite{HW}. The historical line starts with Stinespring's dilation theorem \cite{stin} in 1955, Arveson's extension and boundary programme in 1969, Choi's matrix positivity \cite{choi} and Schwarz inequality results in the 1970s, Choi--Effros's abstract representation theorem in 1977 and Hamana's envelope theorem in 1979. The latter solved existence of the largest boundary ideal, prior to the full boundary-representation theorem. This is not simply a sequence of equivalent formulations: representation proves that order axioms have concrete models, extension concerns morphisms, dilation creates representations on larger carriers, and an envelope specifies a canonical quotient of any generated C*-cover. Subsequent work on tensor products, complete-order duality, matrix convexity, noncommutative Choquet theory, and finite matrix tests made the field structurally rich. In particular a finite-dimensional operator system can have a highly nontrivial infinite-dimensional C*-envelope.
The organizational sequence is axioms, model classes, subsystems, quotients, presentations, limits, decompositions, embeddings, logical theories, classification, approximation, decidability, duality, comparison with other quantum structures, research questions. We treat states, probability, measurements, composition and quantum information as separate chapters, since they change the mathematical objects and cannot be reduced to one generic notion of model. The two detailed reconstruction and graph-gluing results later in the text are from separately verified but unpublished research. Their hypotheses and novelty boundaries are distinguished from established results. One hundred primary specialist papers were examined at relevant statement and proof locations; this does not imply line-by-line independent reproof of the literature. Publication history and distinct versions are identified where needed.

\section{Axioms and abstract representation}
A concrete operator system $S\subseteq B(H)$ is a norm-closed unital complex linear selfadjoint subspace. In the algebraic version the closure is not required. The abstract data are $(S,1,*,\{C_n\}_{n\ge1})$, with compatible salient matrix cones $C_n\subset M_n(S)_{\rm sa}$ and an Archimedean matrix order unit $I_n\otimes1$. Thus if $X\in C_n$ and $V\in M_{n,m}$, then $V^*XV\in C_m$; for every selfadjoint $X$ there is $r>0$ with $rI_n\otimes1\pm X\in C_n$; if $X+\varepsilon I_n\otimes1\in C_n$ for all $\varepsilon>0$, then $X\in C_n$. The matrix norm can be recovered from positivity of the usual $2\times2$ block with $rI$ diagonal and $X,X^*$ off-diagonal. Choi--Effros \cite{ce} identifies exactly these abstract structures with concrete operator systems. The universal direct sum of matrix states separates cones: a failing positive condition admits a separating matrix functional, which is normalized to a matrix state; separation follows from the matrix-order unit.
A morphism is a UCP map, an embedding a unital complete-order embedding, and an isomorphism a surjective embedding. A UCP map preserves the unit and all cones; its range need not have the quotient cone. Two bijective linear maps positive in both directions at scalar level need not be completely positive. The distinction appears already for $M_2$: transpose is scalar positive and involutory, but the partial transpose of a maximally entangled rank-one positive matrix has a negative eigenvalue. The examples later quantify exactly what is lost for marked systems.
\subsection{Changing the matrix ordering}
A scalar Archimedean order unit space admits extreme matrix orderings. With the convention for OMIN/OMAX, positive maps into OMIN and out of OMAX are completely positive. They are not the same as the min/max tensor products: the first modifies cones on a fixed vector space, the second is a construction on a product of spaces. The cone-geometric labels $C^{\min},C^{\max}$ may refer to the smallest and largest positive cones, rather than the OMIN/OMAX functors. We consistently identify the direction by its universal property.
\par\smallskip\noindent\cite{r48} (Theorem 3.22, Proposition 5.2). OMAX on complex AOU space via Archimedeanisation of compressions of diagonal positive scalar blocks; universal positive maps out become CP; OMIN dual universal maps into. For C(X), original=min=max by positivity\ensuremath{\to}CP for commutative domains/codomains. AOU cone generally admits distinct matricial extensions.
\par\smallskip\noindent\cite{r26} (Theorem 3.7, Theorem 4.6). k-positive into \ensuremath{OMIN_{k}} and out of \ensuremath{OMAX_{k}} becomes CP; the former via evaluation in \ensuremath{M_{k}}(C(X)), the latter via Archimedean construction generated by k-positive blocks. Agreement of original k-level cone yields distinct possible extensions; not necessarily sharp-marked systems or finite-dimensional C* envelopes.
\par\smallskip\noindent\cite{r47} (Theorem 4.2--4.3, Corollary 4.2, Theorem 4.4--4.5). For normal matrix-ordered spaces, CP complete contractions extend precisely for gauge-maximal inclusions. Factor gauge contraction via maximal gauge and invoke unitized extension; unital OS inclusions and C* subalgebras gauge maximal, latter by positive/negative functional calculus. General nonunital subspaces need not have this property.
\par\smallskip\noindent\cite{r19} (Theorem 3.4, Theorem 4.8). Accretive Archimedean matrix-order unit space represented by unital real-complete order embedding with matrix norms recovered by block inequalities. Form selfadjoint span and apply Choi--Effros, compare accretive gauges. Generalises to nonunital spaces using gauge embeddings, not assertions about product closure.
\par\smallskip\noindent\cite{r46} (Theorem 2.7--2.8, Proposition 2.10). Abstract real operator system has real concrete complete order embedding, reasonable complexification uniquely fixed by conjugation. Build complexified cones via real block matrices; apply complex representation and realification. A complex system is real complexification iff period-two conjugate-linear complete order automorphism. Real scalar selfadjoint order does not determine real system as in complex AOU; the complex OMIN/OMAX description therefore does not transfer directly.
\section{Typical models, finite-dimensionality and hidden multiplication}
Matrix algebras, spaces of functions, graph operator systems, finite-band spaces of Laurent coefficients, spin systems, and universal operator systems form different basic examples. For $S=\mathrm{span}\{1,T,T^*\}$ the dimension is at most three regardless of the dimension of $C^*(T)$. The two-projection example below has dimension at most three but can have an interval of inequivalent two-dimensional irreducible representations. A concrete finite-dimensional representation $S\hookrightarrow M_N$ implies finite-dimensional envelope, whereas finite vector dimension alone implies neither bounded irreducible dimension nor existence of any finite-dimensional concrete realization. We write those properties independently.
The operator system of a graph $G$ on $n$ vertices is the span of the diagonal matrix units and the edge matrix units in $M_n$. It records nonzero pattern, not general multiplicative closure: multiplication along a path adds those matrix units that are not necessarily incident. The generated algebra is a direct sum over connected components. The C*-envelope is that generated algebra. This is a useful contrast with a generic finite-dimensional system in an infinite-dimensional algebra.
Systems generated by transformations on finite geometric approximations provide a different class. Noncommutative geometry can replace an algebra by a compressed linear space, because multiplication by a cutoff destroys closure under products. The propagation number measures how many products inside the envelope are needed to recover the ambient generated algebra; it is not dimension of the original linear space.
\par\smallskip\noindent\cite{r15} (Theorem 6.3, Theorem 6.10--6.13). Noncommuting 2-cube is (min,c)-nuclear because Z2*Z2 amenable and compatible tensor embeddings; but max and c differ for NC(n)\ensuremath{\otimes}NC(m), n,m\ensuremath{\geq}2. Explicit dual-system scalar positivity inequality yields matrix of values in min but not max; duality gives separation for NC(2), then subsystem retractions extend. Not min=max despite amenable envelope in the two-generator case.
\par\smallskip\noindent\cite{r89} (Theorem 3.8 proof). Span \ensuremath{S_{n}} of unit and Cuntz isometries/adjoints universal for row contractions under UCP maps. Row dilation to Toeplitz-Cuntz isometries orthogonal ranges, identify their span with Cuntz span then compression. Map need not multiplicative; row relation images not isometries generally.
\par\smallskip\noindent\cite{r86} (Theorem 3.6, Theorem 3.7--3.8 proof). NC(d) d\ensuremath{\geq}3 has nc extreme points at every finite level, obtained by irreducible triples of symmetries from three-projection generation, extending tuple by arbitrary symmetries. For n=\ensuremath{2^{m}}, explicit m commuting binary-diagonal symmetries and further mixing symmetry force trivial commutant. Illustrates no uniform finite matrix-level bound for all boundary models.
\par\smallskip\noindent\cite{r61} (Theorem 3.3 proof). Graphs of fixed vertex number are isomorphic iff associated graph OS are unitally completely order isomorphic, iff a unitary conjugates systems. Complete order isomorphism extends through envelope computed by connected components; graph recovery via proposition about conjugation. Distinct from graph homomorphism and arbitrary noncommutative graph classification.
\par\smallskip\noindent\cite{r55} (Corollary 2.12 proof). For finite direct sums of real-eigenvalue Jordan blocks, extreme eigenvalue blocks at least as large as middle blocks: if both extreme blocks size \ensuremath{\geq}2, envelope is sum of their full matrix algebras; remove scalar extreme if in numerical range of opposite larger block. Proof eliminates multiplicities and uses explicit matrix ranges to identify boundary representations. There is no general complex-eigenvalue classification.
\par\smallskip\noindent\cite{r56} (Theorem 3.2 proof). For direct sum as in theorem with scalar irreducible block, boundary iff its scalar lies outside convex hull of other numerical ranges. Membership gives alternative state by convex combination; nonmembership gives corner of numerical range and GNS reducing eigenvector, hence unique character. Finite-dimensional setting; higher-dimensional boundary criterion requires matrix range information.
\par\smallskip\noindent\cite{r64} (Theorem 7.1 proof, Corollary 7.2). For contraction T and nilpotent shift Sn, UCP map \ensuremath{M_{n}}\ensuremath{\to}B(H) preserving prescribed first n-1 powers iff specified nilpotent dilation / Toeplitz positivity criteria; CP follows via positive trigonometric block expressions and Arveson extension. For n=2 range exactly numerical radius \ensuremath{\leq}1/2. Higher n condition fixes powers, not unrestricted matricial range of single Sn; 2017 open statement not current claim.
\par\smallskip\noindent\cite{r62} (Proposition 2.41--42 proof). Propagation number is the minimum product-word span length needed for the envelope, infinity if none. Complete order isomorphisms extend to envelope; stabilization with compact operators preserves product spans in algebraic tensor followed by norm closure, with corner compression reverse. Nonunital stabilization treated in paper's conventions. Invariant not general classification; relates to hidden multiplication complexity.
\par\smallskip\noindent\cite{r63} (Theorem 3.12 proof, Corollary 3.13). Peter--Weyl compression by finite nonempty irrep set for connected compact Lie group has full matrix envelope and propagation \ensuremath{\leq}2. Hilbert-Schmidt orthogonal complement of two-product span yields kernel KB with K\ensuremath{\Lambda} KB=0; analytic nonzero K\ensuremath{\Lambda} and connectedness force KB=0. Dirac spinor-valued kernels do not inherit scalar argument, numerical spectral localizer evidence distinct. Recent preprint.
\par\smallskip\noindent\cite{r67} (Theorem 3.1 proof, Theorem 5.1). Finite n\ensuremath{\times}n Toeplitz OS is complete-order dual of trigonometric polynomials of degree \ensuremath{\leq}n-1 with Fourier evaluation order unit; pairing coefficients explicitly and matrix Fej\'{e}r--Riesz factorization. Restriction of positive map \ensuremath{M_{n}}\ensuremath{\to}B(H) to Toeplitz system is CP, via commutative C*-envelope of its dual. Compression from functions to Toeplitz matrices is different UCP bijection not order isomorphism, e.g. 1+z+z\ensuremath{\wedge}-1.
\par\smallskip\noindent\cite{r69} (Theorem 6.1 proof, Proposition 6.2). Positive operator-valued block Toeplitz has factorization by compression of unitary Toeplitz matrix on dilation space; Ando obtains CP map on C(T), then Stinespring. Unit with finite spectrum yields separability; finite matrix coefficient case can compress to finite dimensional moment span. Requires Toeplitz structure, not arbitrary positive bipartite matrices.
\section{Subsystems, embeddings and sharp generators}
\begin{proposition}[Named generating projections]
Let $S\subset A$ and $T\subset B$ be unital operator systems. Assume $S$ contains projections $(p_i)$ generating $A$ as a C*-algebra, and $T$ contains projections $(q_i)$ generating $B$. If a complete-order isomorphism $\phi:S\to T$ carries $p_i$ onto $q_i$, it extends to a *-isomorphism $A\to B$ with the indicated generator correspondence; every labeled *-polynomial equality survives.
\end{proposition}
\begin{proof}
Represent $B$ faithfully on a Hilbert space and extend $\phi$ by Arveson's theorem to a UCP map $\Phi:A\to B(H)$. For each $p_i$, $\Phi(p_i^*p_i)=q_i=\Phi(p_i)^*\Phi(p_i)$ and similarly for $p_i p_i^*$. By the multiplicative-domain criterion \cite{choimd} $\Phi$ is multiplicative on $A$. Its image is $B$ because it sends the generators onto the generators of $B$. Apply the same construction to $\phi^{-1}$; the two *-homomorphisms are inverse since their compositions fix every designated generator.
\end{proof}
If the full matrix-order reconstruction question and the labeled envelope question are interpreted as full matrix-cone agreement with correspondence of named generating projections at degree one, they cannot hide a difference in longer-word multiplication. This known-mechanism deduction is not claimed to be novel. If labels omit generators, or only a finite initial segment of matrix levels is known, it is a different problem.
The preceding proof is a precise lifting property for marked projections, but it is not a general statement about arbitrary concrete inclusions. The map $(a,b)\mapsto\mathrm{diag}(a,b,(a+b)/2)$ embeds $\C^2$ into $M_3$ with a UCP coordinate inverse, and sends $(1,0)$ to an effect with eigenvalues $1,0,1/2$. Thus the category of concrete operator systems with complete-order embeddings does not automatically map to marked projection logics preserving projections. One must demand the sharp labels separately.
For any subsystem $D\subset S\subseteq A$, Arveson extension gives UCP maps on a larger C*-domain when the target is $B(H)$; if the target is a noninjective C*-algebra, no such unrestricted assertion follows. A *-representation of the domain with a fixed unitary or projection in its multiplicative domain yields an exact intertwining constraint. The same mechanism proves invariance of associative polynomial identities only when the generators are retained. We return to marked sharp systems in the measurement chapter.
\par\smallskip\noindent\cite{r5} (Theorem 3.1). Every matrix element attains norm in a boundary representation. Choose pure norming state on matrix C*-cover via compact face, compress and dilate pure CP map to maximal pure map; irreducible unique extension yields norming representation. No finite-dimensional bound on boundary representations.
\par\smallskip\noindent\cite{r71} (Theorem 3.1--3.3 proof, Remark3.4). For separable S, each element norm is attained at a boundary representation, by first finding pure finite matrix state realizing norm and dilating to a boundary representation. Matrix amplification obtains analogous individual matrix-level norm attainment. No one boundary representation necessarily norms every point, and boundary dimension may be infinite.
\par\smallskip\noindent\cite{r75} (Theorem 2.11, Corollary 2.12--13 proof). Fully compressed separable OS generates envelope, identity direct sum of strongly peaking irreps once each; complete order isomorphism yields unitary equivalence through envelope correspondence; equal matrix range determines fully compressed marked tuple. Minimal reducing subspace stronger distinction vs all proper compressions.
\par\smallskip\noindent\cite{r79} (Section3 proof nonsingularity and matrix extremes, Section4). For compact tuple, nonsingularity characterized through crucial/matrix extreme spanning points, then full compression equivalently multiplicity-free plus trivial Shilov ideal (also minimal+nonsingular). Use pure state dilation to boundary rep, nonzero extremes from compact direct irreducible summands; avoid generalizing to noncompact tuple absent hypotheses.
\par\smallskip\noindent\cite{r9} (Theorem 6.2, Theorem 6.3). Regular unitary-invariant complete NP space on ball other than Hardy disk, kernel series coefficients a\_n: associated norm-closed algebra hyperrigid exactly when sum a\_n diverges. Split representations into multiple identity and quotient spherical unitaries, verify UEP; convergent case nonboundary evaluation characters. Operator algebra example connected to systems via A+A*, not general hyperrigidity conjecture.
\par\smallskip\noindent\cite{r23} (Theorem 2.3, Corollary 3.1, Corollary 3.3). CP order-zero map on C*-algebra factors as commuting positive h times supporting *-homomorphism in multiplier algebra; CPC correspondence with cone *-homomorphisms. Functional calculus and support yields factorisation, tensor/amplification stays order zero. Domain requires associative multiplication, not arbitrary operator system.
\section{Quotients, kernels and order distortion}
An operator-system kernel $J$ is a kernel of a UCP map. The vector quotient $S/J$ has the Archimedeanized quotient cones: the class of a Hermitian matrix $X$ is positive if for every $\varepsilon>0$ some Hermitian $Y\in M_n(J)$ satisfies $X+Y+\varepsilon I_n\otimes1\ge0$. A surjective UCP map is a complete quotient if its induced map out of this quotient is a complete-order isomorphism. The algebraic quotient by a closed two-sided ideal in a C*-algebra is a special case, not the general one. Its operator-space quotient and its operator-system quotient agree in that algebraic case; they can differ substantially for systems.
The finite-dimensional dual $S^d$ carries the matrix cones arising from completely positive maps $S\to M_n$. A faithful positive functional defines its order unit. In this convention a complete quotient is dual to a complete-order embedding (with unitality qualifications determined by the chosen dual units). The failure of complete quotient order is a substantive obstruction: positivity at each fixed level and asymptotic strict lift must not be replaced by an exact positive lift without a separate proximinality assumption. Matrix-system lift questions are therefore not simply algebra-ideal questions.
\par\smallskip\noindent\cite{r2} (Theorem 5.7, Corollary 5.8). Exactness (1-exact) equivalent to (min,el)-nuclear and C*-restricted version; canonical maps for quotients through B(H) maximal tensor products; use free-group C*-quotient to test arbitrary targets then universal covers for systems. Local to finite-dimensional subsystems; not all finite-dimensional systems exact.
\par\smallskip\noindent\cite{r39} (Theorem 2.4, Corollary 2.5). Canonical UCP surjection \ensuremath{M_{n}}\ensuremath{\to}W\_n generated by universal u\_i u\_j* with kernel traceless diagonal J\_n is complete quotient; envelope of \ensuremath{M_{n}}/J\_n is full C*(\ensuremath{F_{n-1}}). Use positive matrix factorisation and operator-system quotient duality; relative free generators enough unitaries. Finite-dimensional quotient can have infinite-dimensional envelope.
\par\smallskip\noindent\cite{r42} (Theorem 4.8--4.9, Corollary 4.12). Potentially nonunital OS dually equivalent to pointed compact nc convex sets via nc quasistate spaces and affine functions vanishing at distinguished zero. Unitization identifies unital affine space; morphisms correspond to precomposition with affine maps in opposite direction, embedding iff dual surjection under specified definition. Bare complete-isometric complete order embedding need not be unitization embedding.
\par\smallskip\noindent\cite{r52} (Theorem 4.5 proof, Corollary 4.4). Coproducts of direct sums of matrices with unbounded constituent matrix sizes give universal quotient systems with LP and min=max when tensoring B(H). Embedded/retracted standard matrix coproduct via corner compression and scalar padding; universal maps. DCEP characterised by comparison with that test system, min=c on universal system equivalent historical Kirchberg conjecture now false.
\par\smallskip\noindent\cite{r90} (Theorem 3.5--3.6 proof, Proposition 2.1). Cuntz tensor equality with unital C*-algebra A equivalent to complete quotient property for finite star-shaped matrix system E\_n\ensuremath{\to}\ensuremath{S_{n}} after min tensor and to block strict-positivity lifting. Uses max projectivity and E\_n C*-nuclearity; \ensuremath{S_{n}} not min=max for arbitrary OS despite C*-nuclearity. Strict positivity vs boundary positivity important.
\section{Free generators, presentations and universal constructions}
Common-unit coproducts arise from a linear direct sum followed by the relations identifying its units. The C*-algebraically generated cover of a system can be chosen universal for UCP maps, or minimal in the quotient sense. In a universal cover every UCP map into a unital C*-algebra extends multiplicatively as a representation of that cover; this is not claimed for the original concrete carrier. Its generators satisfy all the linear and matricial-order relations of $S$ but need not satisfy multiplication relations inherited from an arbitrary initial concrete embedding.
The distinction is especially useful for the operator system generated by probabilistic context labels. A partition of unity into general effects and a sharp partition into pairwise orthogonal projections have identical linear normalization relations. However sharpness is polynomial in multiplication, and UCP maps allow nonsharp effects. The universal system of a contextuality scenario records the former; a quotient of the universal C*-presentation can encode the latter. For several contexts, the distinction affects existence of common dilations.
\par\smallskip\noindent\cite{r87} (Proposition 3.3--3.6 proof). Coproduct S\ensuremath{\oplus}\_1 T has positive matrix class s+t iff scalar matrix shift \ensuremath{\lambda} yields s-\ensuremath{\lambda}\ensuremath{\geq}0 and t+\ensuremath{\lambda}\ensuremath{\geq}0. For unital C*-algebras agrees with OS internal sum in unital free product; GNS common Gram vectors identify ancillary systems to realize compatible state pair. Shared unit only; general amalgamation separately Kerr--Li.
\par\smallskip\noindent\cite{r18} (Theorem 3.9, Theorem 3.2 prior result). For n,m\ensuremath{\geq}2 maximal tensor system correlation set Bqmax equals all matrix contractions in \ensuremath{M_{nm}}. Construct positive block Choi matrix I+\ensuremath{\chi}+\ensuremath{\chi}*, corresponding functional kills quotient kernel and normalise to state. Exact maximal unitary correlation set, not commuting or spatial model equality.
\par\smallskip\noindent\cite{r33} (Theorem 5.10, Theorem 5.11). Positive contraction satisfying abstract projection criterion admits complete order representation mapping it to actual projection, using 2x2 abstract compression by p\ensuremath{\oplus}(1-p) and direct sum of UCP tests. Universal property of envelope passes projection identity through *-quotient, hence simultaneous realisation of all abstract projections. Not automatic for arbitrary effects or all OMP diagrams.
\par\smallskip\noindent\cite{r34} (Theorem 4.4). Given full-dimensional witness system spanned by projections satisfying linear relations, cyclicly enlarge cone orderings by projection compression tests and take inductive limit; properness follows injective CP map to witness, each generator abstract projection, universal CP map to specified target. Dimension/properness condition essential; not arbitrary linear data always admits nondegenerate sharp representation.
\par\smallskip\noindent\cite{r21} (Theorem 4.3, Corollary 4.5). Dilating contextuality scenario iff its universal positive-operator representation system identifies completely order-isomorphically with projection-generated system; equivalent to sharp canonical generators in envelope. Dilation via UCP on envelope and Stinespring; scalar general and quantum model sets coincide under this hypothesis. Not every scenario dilating, not automatic faithful joint lattice embedding.
\par\smallskip\noindent\cite{r95} (Theorem 3.6--3.8 proof, Theorem 3.9). Hyperrigid generating operator subsystem has ambient as envelope; for universal quantum map system, images of units/unitaries under tensorized representation agree, multiplicative domain identity propagates to coefficients. Gives hyperrigidity for this concrete system, not general Arveson conjecture.
\section{Products, limits and gluing}
The categorical direct product of finitely many concrete unital systems is their coordinate direct sum. It should not be confused with the coproduct over a shared unit or with the tensor product. Products preserve positivity coordinatewise. The following amalgamation theorem gives existence of faithful local embeddings over a common interface without modifying the local matrix order. It solves the ordinary local-data question, not arbitrary cross-vertex multiplication conditions.
The local-data amalgamation hypothesis is that a finite tree of finite-dimensional operator systems has specified common unital complete-order edge embeddings, and one wants simultaneous preservation of finitely many positive/nonpositive matrix tests at the individual vertices. There is an elementary positive result substantially stronger than just the finite tests.

\begin{proposition}[Tree amalgamation of complete-order systems]
Let a finite tree carry operator systems $S_v$ and common operator systems $D_e$ with specified unital complete-order embeddings into both incident vertices. There is a concrete operator system $S\subset B(H)$ and unital complete-order embeddings $j_v:S_v\to S$ whose restrictions agree exactly on each edge. If the individual $S_v$ are given inside $M_{d_v}$ then one can take $S\subset M_{\sum_v d_v}$.
\end{proposition}
\begin{proof}
First take a single edge and identify $D$ with its images in $S_1\subset B(H_1)$ and $S_2\subset B(H_2)$. By Arveson, the inclusion of the first copy of $D$ into $B(H_1)$ extends along the second copy to a UCP map $\psi_2:S_2\to B(H_1)$. The opposite inclusion extends to $\psi_1:S_1\to B(H_2)$. Form
\[
 j_1(x)=x\oplus \psi_1(x),\qquad j_2(y)=\psi_2(y)\oplus y .
\]
These are UCP, agree exactly on $D$, and reflect every matrix positive cone: the coordinate projection onto the original representation is UCP and is a left inverse. The span of their images is an operator system. If original carriers are finite dimensional their direct sum has dimension $d_1+d_2$. Root a finite tree and inductively apply the construction to its current connected subtree and one newly attached leaf. The shared subsystem embeds completely order isomorphically into the current system by the existing parent embedding. Every previous complete-order embedding composes with the new one; every identified edge remains identified. At the end all vertices embed and dimensions add.
\end{proof}
The construction need not yield exact intersection or the universal pushout. The abstract pushout over a common subsystem, with complete-order embeddings and exact intersection, is already available in Kerr--Li \cite{r7}, Definition 2.5, Proposition 2.6, Corollary 2.7 and Proposition 2.8. The following finite-carrier refinement is useful for quantitative questions, without a claim of priority.

\begin{proposition}[Exact intersection in a finite carrier]
For $S_i\subset M_{d_i}$ and a common complete-order unital subsystem $D$, there are unital complete-order embeddings into a matrix algebra $M_m$, identifying $D$ and with intersection precisely its image, where
$m\le d_1+d_2+2(\dim_{\C}S_1-\dim_{\C}D)$.
\end{proposition}
\begin{proof}
Choose a real basis $h_1,\ldots,h_k$ for the annihilator of $D_{\rm sa}$ in $(S_{1,{\rm sa}})^*$, and extend each by real Hahn--Banach to a hermitian functional on $M_{d_1}$. Since $1\in D$, its Jordan decomposition has positive and negative parts of equal nonzero mass. Normalization gives two states $\alpha_l,\beta_l$ with equal restrictions to $D$ and with difference a positive multiple of $h_l$ on $S_1$. Extend the common state on $D$ to a state $\gamma_l$ on $S_2$ by positivity-preserving extension. Append to each of the two direct-sum maps above the scalar coordinates $(\alpha_l,\beta_l)$ and $(\gamma_l,\gamma_l)$ respectively. These remain UCP complete-order embeddings and identify $D$. Equality of the enlarged images implies $h_l(x)=0$ for every $l$ (extend complex-linearly from the self-adjoint parts), so $x\in D$. The second map is injective and already agrees on $D$, hence its preimage belongs to $D$ as well. The dimension estimate is immediate.
\end{proof}
Applying this argument successively to a growing tree preserves all prior intersections through injective embeddings and realizes exact adjacent intersections. The resulting bound grows with the dimensions of accumulated subsystems; sharp optimal bounds are not asserted.

For an arbitrary finite-dimensional abstract input one may not have a finite matricial representation. But the local amalgamation problem only asks preservation of finitely many matrix certificates. The following compression argument supplies an explicit finite carrier even in that situation.
\begin{proposition}[Finite specified matrix tests]
With the preceding hypotheses, suppose each vertex has finitely many specified matrices declared either positive or self-adjoint nonpositive in the given system. Then there is a common finite matrix carrier and unital CP maps agreeing on all edges that preserve each specified positive and nonpositive test. Its dimension can be taken at most $\max(1,\sum_{a}k_a)$, summing over the sizes of the nonpositive matrices. This does not assert complete-order embeddings after compression.
\end{proposition}
\begin{proof}
Use the preceding tree amalgamation theorem to identify all systems concretely in one $B(H)$. For each specified nonpositive self-adjoint matrix $X_a\in M_{k_a}(B(H))$, choose a vector $\xi_a$ in $H^{k_a}$ with $\langle X_a\xi_a,\xi_a\rangle<0$. Let $W$ be the span of all its components over every such $a$, adding one arbitrary unit vector if the list is empty. Compression by $P_W$ defines a unital CP map into $B(W)$. It preserves positivity at every matrix level. It preserves the exhibited negative quadratic form because the full witness vector belongs to $W^{k_a}$. It also preserves all edge equalities since the compression is a common linear map. The dimension estimate follows immediately.
\end{proof}
Non-self-adjoint matrices are necessarily nonpositive; to preserve a designated such test, include a nonzero coefficient witness for its difference from its adjoint, at a cost of at most two extra carrier vectors. If a finite list also requires distinct labels, include a finite family of coefficient tests separating their differences; compression onto the span of input and output witness vectors gives an analogous explicit bound (at most two extra vectors per inequality). For scalar self-adjoint nonzero differences one vector suffices by the polarization identity. These tests should be listed as distinct requirements; vertex-local complete-order embeddings are automatically injective before compression.

The theorem settles the local-data amalgamation question under the stated assumptions. A stronger version would require information across vertices. It is an elementary consequence of Arveson's extension theorem; no priority claim is made. The residual classification concerns optimal matrix size with exact intersection, compatibility of incomplete matrix-level edge data, or specified cross-vertex matrix entries. For example equal scalar cones on an edge do not imply compatibility of levels two and higher. If two edge markings induce disagreeing higher-level cones, a complete-order faithful joint embedding is impossible, because the induced matrix order on the single image would have to equal both.

\subsection{Limits and categorical comparison}
In the category of UCP maps, intersections of fixed concretely embedded systems are pullbacks: an arrow agreeing through both inclusions has a unique UCP factor through their intersection. This observation does not establish that arbitrary common-interface pushouts preserve the original intersections; this is the separate theorem of Kerr--Li. Colimits of directed systems require specifying whether connecting maps are embeddings; quotients and min or commuting tensor product need not interchange indiscriminately.
\par\smallskip\noindent\cite{r7} (Proposition 2.6, Section 2 Proposition 2.8). Complete order amalgam of unital embeddings through universal C*-covers and full amalgamated C* free product; equality of intersection with shared subsystem via separating UCP maps, order injectivity. Independent prior art for exact amalgamation, not optimal finite matrix size or mixed product conditions.
\par\smallskip\noindent\cite{r37} (Theorem 4.21 proof, Theorem 4.24, Theorem 4.39). OMAX commutes with AOU inductive limits by adjunction/concrete universal maps. For complete order embeddings, universal C* cover commutes with inductive limit. For commuting tensor product require additionally complete order embeddings after tensoring by T; use universal covers and C*-max tensor colimits. Not arbitrary directed diagrams or sharp quotient automatic.
\par\smallskip\noindent\cite{r8} (Theorem 3.14, Corollary 3.15). For their operator-system dynamical system and specified generating set, envelope of reduced crossed product is reduced crossed product of envelopes. Maximal dilation integrates with regular group representation and remains maximal; hyperrigidity preserved by unique extension on both coefficient and group subalgebras. The theorem is not asserted for arbitrary full crossed products.
\subsection{The local-to-global boundary}
The free-product argument, the scalar annihilator construction and finite witness compression are three distinct mechanisms. The first preserves the complete-order embeddings but does not bound a finite matrix carrier; the second provides exact linear intersections for finite concrete input; the third preserves only specified finite tests. An intersection of linear ranges is not a product relation. In particular a compression can satisfy a cone test while failing an associative equality, even on two individually sharp-looking local generators unless their images are in its multiplicative domain. These distinctions recur in the sharp-image compression theorem below and in the binary graph comparison.
\section{Decomposition and structural invariants}
The canonical injective and C*-envelopes isolate minimal information. Hamana's theorem \cite{r81} is a major structural boundary: one constructs the injective envelope as a rigid essential extension, and the C*-envelope as the generated algebra within it. For any concrete generated cover, a quotient map fixes the marked system, and its kernel is the Shilov ideal. Consequently complete order determines a canonical associative cover, but not every associative relation in a larger cover.
Peaking, boundary and pure representations give related but distinct properties. A boundary representation is irreducible with the unique CP extension of its restriction. A strongly peaking representation is selected by a strict uniform inequality at a matrix level. An individual norm can be attained at some boundary representation without all norms being attained at the same representation. The complete order isomorphism of a fully compressed system need not characterize all its possible presentations; it identifies its fully compressed realization. Matrix convex duality allows the irreducibles to be studied through extremal matrix states rather than by decomposing the scalar state space alone.
\par\smallskip\noindent\cite{r81} (Theorem 4.1, Corollary 4.2, Theorem 4.4 proof). Existence and uniqueness of injective and C*-envelopes, boundary ideal largest ideal for which quotient is completely order embedding. Construct rigid minimal injective extension, obtain C*-envelope generated therein, universal quotient property; every boundary ideal is contained in kernel onto envelope. Original source, not a modern restatement.
\par\smallskip\noindent\cite{r78} (Theorem 3.2 proof, Lemma3.1). Canonical embedding R\ensuremath{\to}I(R) pure iff envelope prime. Injective envelope monotone complete, primality and factor property linked; extend CP splits and use rigidity/purity of identity on injective factor. Statement only for injective-envelope embedding, not all embedding choices or pure identity R.
\par\smallskip\noindent\cite{r97} (Theorem 3.8 proof). \ensuremath{\Delta}-equivalence via complete-order embedded TRO equivalence iff stabilization by compact operators admits completely positive completely isometric isomorphism (equiv Hermitian complete isometry). Linking module and stable direct-sum amplification; coarser than complete order equivalence, relates invariants and representation categories.
\par\smallskip\noindent\cite{r98} (Theorem 6.2.5 proof). Dual of symmetrisation E*\ensuremath{\otimes}\_s E contains canonical complete order embedded (\ensuremath{E^{d}})*\ensuremath{\otimes}\_s \ensuremath{E^{d}} by bilinear multiplication of functionals, onto in finite dimension. Haagerup duality and positivity via test evaluations. Not necessarily complete isometry; underlying symmetrisation need not be operator system absent order unit.
\section{Representations, dilation and the current hyperrigidity boundary}
For a UCP map $\Phi:A\to B(H)$, Stinespring's theorem gives an isometry $V:H\to K$ and unital *-representation $\pi$ with $\Phi(a)=V^*\pi(a)V$. This Hilbert-space construction is valid without assuming finite dimension; obtaining exact finite carriers for the relations of a finite tuple is an additional theorem. FDI, where all irreducible representations of the C*-domain are finite dimensional, supports an exact finite-dimensional dilation of any finite-dimensional UCP observation, whereas general RFD supplies approximate rather than automatically exact dilation.
Unique extension to the algebra is central for hyperrigidity. It is essential in surveying the current state to distinguish the theorem that boundary representations norm every operator system from the claim that all irreducibles being boundary representations implies hyperrigidity. The latter is false in general: three recent investigations exhibit counterexamples with different attributes. The finite-dimensional adjective in a title can refer to the subsystem rather than the covering algebra. We distinguish this explicitly.
\par\smallskip\noindent\cite{r84} (Theorem 3.3 and Proposition 3.4 proof). For unital FDI C*-algebra A, finite-dimensional S\ensuremath{\subset}A and UCP S\ensuremath{\to}B(H) with H finite-dimensional admit finite-dimensional representation dilation. Matrix extreme decomposition finite via matrix Minkowski; pure maps extend to FDI boundary reps. For r-subhomogeneous, dimension\ensuremath{\leq}r\textsuperscript{2} dim(H)\textsuperscript{3}(dim(S)+1). Distinct from approximate version RFD; not arbitrary finite-dimensional S in arbitrary A.
\par\smallskip\noindent\cite{r57} (Theorem 3.1, Corollary 3.2 proof). Separable S embeds completely order into O2 iff C*-envelope exact. Forward exactness via generated subalgebra of O2 and quotient onto envelope; reverse Kirchberg embedding. Exact S alone insufficient (Gurarij OS); containing enough generating unitaries ensures envelope exactness.
\par\smallskip\noindent\cite{r32} (Theorem 7.6, Theorem 7.8, Corollary 7.9). Maximality of positive measure in dilation order iff multiplication/GNS representation has UEP on affine function system; general function system via canonical quotient from state-space continuous functions. Maximal CP dilations and compression show equivalence. Distinguish Choquet measure maximality, which is a different order; Question8.4 historically open, recent 2026 counterexamples relevant.
\par\smallskip\noindent\cite{r28} (Theorem 2.1, Theorem 6.1, proof final). For commutative unital algebra generated by normal t, set of monomials t*\ensuremath{\wedge}m \ensuremath{t^{n}} generates A and includes non-diagonal (p,q), diagonal (r,r) with p+q<2r implies hyperrigid. Compression identities and Schwarz estimates give reducing conclusion; generation extends identity. Positive subclass unaffected by general 2026 commutative counterexamples.
\par\smallskip\noindent\cite{r29} (Theorem 1.1, proof). Rank-one perturbation of unitary T generates operator algebra A with type I C* cover B, split extension of C(T) by compacts. Quotient bilateral-shift representation has nontrivial dilation by identity representation (offdiagonal corner); identity and quotient characters all boundary. Refutes general conjecture and type I case, not originally commutative. Pass to operator system via A+A*.
\par\smallskip\noindent\cite{r30} (Theorem 2.5, preceding compact ideal lemma). Finite-dimensional generating system Sc from four selfadjoint generators on L2(S3) plus scalar summand; compact perturbation yields split extension with irreducible identity and point evaluations. The diffuse quotient representation has nontrivial dilation to identity, while the listed irreducibles have UEP. Finite-dimensional operator SYSTEM, not ambient C*-algebra.
\par\smallskip\noindent\cite{r31} (Theorem 2.3, Theorem 2.4, Corollary 2.7). For separable A=C*(S), all irreducibles are boundary iff each representation has unique TIGHT UCP extension with range \ensuremath{\pi}(A)''. Use cyclic decomposition and measurable splittings of bidual selfadjoints, normal pure-state separation forces agreement. Nuclear A links this to Korovkin rigidity. Does not restore unrestricted hyperrigidity because range restricted.
\par\smallskip\noindent\cite{r13} (Theorem 1.1, Theorem 3.2, Corollary 3.3, discussion). Weighted l\_p compact ball with closed extreme boundary admits affine function system for which all point evaluations UEP yet diffuse representation non-UEP. Walsh-basis isometry yields nonmultiplicative compression agreeing on generators. Finite-dimensional affine function system on compact convex body in \ensuremath{R^{129}} (dimension130) explicit via truncated epigraph and Walsh isometry moments. Distinguish smallest affine dimension question; authors report improvement to 57 and conjecture 4, proof of 129 explicit. No counterexample for finite-dimensional ambient C* asserted.
\subsection{From order to multiplication: four different mechanisms}
Choi--Effros gives a realization of matrix order, Hamana gives a canonical minimal C*-cover, and the boundary-representation theorem identifies norming irreducibles. These are existence and uniqueness theorems at distinct levels. Arveson's unique-extension property controls extensions to a particular cover; it is stronger than an ability to extend by complete positivity. Hyperrigidity asks for a simultaneous representation-level determination by the system, and the recent counterexamples show why one cannot infer it solely from irreducible boundary behavior. When enough generating unitaries or sharp projections are named, the Schwarz equalities put these generators in a multiplicative domain, giving a separate concrete mechanism to reconstruct the marked associative algebra. This mechanism does not require a general hyperrigidity conjecture.
\section{Logical language and equational information}
The appropriate typed signature for general operator systems has scalar operations and involution, unit and matrix-cone predicates at all finite levels. Ordinary algebraic *-polynomial identities do not define operations on arbitrary systems. Exact equations involving multiplication can be stated in the generated cover or interpreted only for designated words whose evaluations are included; these two semantics are not interchangeable. Continuous logic allows metric sorts for matrix spaces and norms. The algebraic subclass has a uniformly definable multiplication in the relevant operator-system language under the hypotheses of Goldbring--Sinclair. This logical definability result is not a consequence of scalar order alone and does not imply a finite equational basis for arbitrary OML.
\par\smallskip\noindent\cite{r24} (Lemma1, Theorem 2, Corollary 3, Proposition 8, Corollary 10 and Corollary 13). Unital C*-algebras elementary in continuous OS language; multiplication uniformly definable there; \ensuremath{\forall}\ensuremath{\exists}\ensuremath{\forall} axiomatizability but neither shorter indicated prefixes. Block matrix norm expression with ambient square-root witness yields approximate product error \ensuremath{\leq}4\ensuremath{\sqrt{\vphantom{x}}}\ensuremath{\varepsilon}, elementarity forces multiplicative closure. Enrich unitary predicates and apply chain criteria to obtain complexity result. Not arbitrary subsystem internal product claim.
\par\smallskip\noindent\cite{r25} (Lemma4.9, Theorem 4.10, Corollary 4.11). Matrix sequence not finitely approximately injective in their defined uniform sense, B(H) not FAE. If FAE held, uniform finite-level extension bounds would define 1-exact operator spaces by sequence of types, contradict earlier nondefinability theorem. Exact quantified norm/target setting needed, not blanket denial of all finite tests.
\par\smallskip\noindent\cite{r43} (Lemma3.2, Theorem 3.3). Separable 1-exact OS is nuclear iff embeds completely order-isomorphically into Gurarij operator system GS with UCP projection onto image. Approximate extension characterised by near complete isometry and error controlled by dimension and \ensuremath{\sqrt{\vphantom{x}}}\ensuremath{\delta}; construction via analogue of earlier operator-space amalgamation theorem. Not all separable systems or exact finite embeddings.
\par\smallskip\noindent\cite{r45} (Theorem 4.8, Proposition 4.7 preceding, Corollary 4.9). Stable Ramsey property modulus 3\ensuremath{\delta} for indicated \ensuremath{M_{q}}, q-minimal R-system and exact finite-dimensional R-systems, with R separable nuclear or appropriate q-minimal assumptions. Approximate amalgamation and finite-dimensional injective systems support reduction to Ramsey results. Extreme amenability of Fraisse limit stabilizers. Not arbitrary operator system category or exact isomorphism of finite tuples.
\section{Classification by matrix range and order}
For a spanning selfadjoint list $T=(T_1,\ldots,T_d)$ define its matrix range $W_n(T)=\{(\phi(T_i))_i:\phi:S\to M_n\text{ UCP}\}$. Each level is compact and the family is closed under compressions and direct sums. Matrix range inclusion corresponds to the existence of a UCP interpolation map, with direction reversed: a candidate target tuple must have its range included in the source range. Thus equality for a marked list characterizes its complete-order type, including linear relations detected by the cones. In this description the scalar range $W_1$ is merely the usual joint numerical range after convexification.
Borel smoothness of finite-dimensional operator-system classification does not alone imply a finite computable list of numerical invariants. Nor does a finite number of generators as a linear operator system imply a finite concrete representation. For full matrix-pencil realization, scalar free-spectrum geometry must be distinguished from all-level free geometry.
\par\smallskip\noindent\cite{r58} (Theorem 4.1 and proof). Complete order isomorphism of finite-dimensional operator systems is smooth in Borel reducibility. Fixed dimension parametrized via complete norm data on finite basis; Borel map to compact metrizable class space. Smooth need not mean finite-dimensional matrix representability or algorithmic equality.
\par\smallskip\noindent\cite{r6} (Theorem 6.7, Theorem 6.9). Wmax([-1,1]\ensuremath{\wedge}d)\ensuremath{\subseteq}Wmin(product [-a\_j,a\_j]) iff sum a\_j\ensuremath{\wedge}-2\ensuremath{\leq}1. Necessity anticommuting Clifford witnesses, sufficiency Halmos dilation + induction commuting block construction, dilation size 4\ensuremath{\wedge}(d-1) times input. Exact l\_p ball constant d\ensuremath{\wedge}(1-abs(1/p-1/2)). Not an unrestricted projection sharp-dilation or multiplicative preservation statement.
\par\smallskip\noindent\cite{r44} (Theorem 3.26, preceding minimality lemma). Compact convex K has minimal normal tuple with W(N)=Wmin(K) iff isolated extreme points dense in all extreme points. Spectrum and spectral projections yield diagonal model; excluding redundant summands enforces minimality. Non-normal minimal tuples or compact tuples with zero vertex require separate analysis.
\par\smallskip\noindent\cite{r74} (Corollary 5.10, Theorem 5.13 proof). Matrix range inclusion yields prescribed completely positive interpolation; for bounded pencil domain all-level free spectrahedral inclusion yields UCP mapping coefficients. Polar bidual and matrix range duality, finite compression and separation. Without origin interior or boundedness adapt carefully; scalar inclusion not enough.
\par\smallskip\noindent\cite{r72} (Theorem 1.1 and Section2.1 proof outline). Real monic operator pencils: all-level inclusion equivalent to a dilation identity after adjoining scalar pencil 1; CP map of extended coefficient systems, Arveson extension and Stinespring. Removes finite coefficient dimension and bounded scalar-level assumptions; unmonic pencils not covered. Finite matrix Gleichstellensatz Theorem1.2 and infinite-dimensional counterexamples distinguish equality from representation equivalence.
\par\smallskip\noindent\cite{r35} (Theorem 4.1, Lemmas4.9--4.10). Matrix extreme point iff irreducible and block-Arveson boundary (not full Arveson boundary). Decompose bounded-size block dilation; matrix extreme gives each nonzero component equivalent to X, irreducibility forces compression coefficients scalar, offdiagonal vanishes. Converse intertwiners force equivalent summands. Version v2 repairs hypotheses of other theorems.
\par\smallskip\noindent\cite{r36} (Theorem 3.27, proof). For bounded SOT-closed operator \ensuremath{\Gamma}-convex set containing 0 with \ensuremath{\Gamma}(0)=0, \ensuremath{\Gamma}-extreme points exist and recover via SOT closed operator convex hull of \ensuremath{\Gamma}-images and pullback. Apply operator Krein--Milman to bounded weak* compact \ensuremath{\Gamma}-image hull, recover preimages and identify extremes. Operator-level result, not automatically finite-dimensional \ensuremath{\Gamma}-extreme witness.
\par\smallskip\noindent\cite{r53} (Theorem 2.9, Corollary 2.12, question3). For triple anticommuting symmetry pencil DF[3], free extreme points at levels 4,6 obtained from explicit block matrices by exact nullspace and irreducibility linear system checks, therefore not minimal matrix convex and polar not maximal. Orthogonal transforms yield infinitely many classes. Eq2.5 parsed text repeats C2 in third block, so formulas must be checked in typeset PDF before reuse; no independent exact computation claimed. Later lifting/exactness questions remain scoped.
\par\smallskip\noindent\cite{r82} (Theorem 3.2, Theorem 4.7 proof). Largest matrix cone over salient cone has finite matrix realization iff polyhedral; smallest cone over polyhedral cone finitely realizable iff simplex. Polyhedral diagonal pencils give positive direction; nonpolyhedral section reduces to dimension3, exposed/common eigenvector obstruction; faces reduce smallest-cone problem. Notation cone maximal means largest positive cones (opposite direction from OMAX OS functor).
\subsection{Two useful low-dimensional distinctions}
The original theorem asserting all spin tuples of a fixed cardinality have one marked complete-order type was declared false in its published corrigendum \cite{spinfix}. This is a particularly instructive example of the difference between scalar anticommutator data and associative orientation. The ordinary Pauli triple and the triple obtained by reversing one sign generate $M_2$; both satisfy the same pairwise anticommutators. If an order isomorphism at every matrix level preserved the three labels it would extend to a *-isomorphism by the sharp-generator proposition, contradicting the sign of $XYZ=iI$. The two-generator and Weyl-pair situations are different. Unmarked subspaces of a traceless qubit algebra may be rotation-equivalent although labelled tuples are not.
\par\smallskip\noindent\cite{r76} (Theorem 3.1 and Proposition 4.1; published corrigendum DOI 10.1016/j.laa.2021.11.023 abstract verified). The historical theorem requires correction: Theorem3.1 asserts all spin tuples same marked complete order type, explicitly declared incorrect as stated by authors' 2022 corrigendum, LAA635 pp201--202. The incorrect universal assertion is not used here. Pauli tuple and sign-reflected tuple generate \ensuremath{M_{2}}; preserving all three would require *-automorphism and violate oriented product relation. Safe Proposition 4.1 envelope of full generated matrix algebra via simplicity; use independent elementary proof. Corrigendum full body not acquired; not separately counted.
\par\smallskip\noindent\cite{r77} (Theorem 2.7 proof, Corollary 2.8--2.10). Any pair of finite-dimensional p-th order unitaries satisfying uv=\ensuremath{\zeta}vu for primitive \ensuremath{\zeta} is repeat representation of standard p-dimensional Weyl pair; coordinate decomposition forces p divides d and marked complete order isomorphism. Arveson UCP extension; p\ensuremath{\times}p case unitary equivalence. Higher tuple claims distinct and prior spin universal assertion corrected.
\par\smallskip\noindent\cite{r100} (Proposition 3.1, Theorem 3.7, Theorem 3.11 proof). Finite quantum graph equivalent to operator space V stable under commutant bimodule action, undirected iff adjoint-closed; loop-free criterion uses block trace zero. For full matrix algebra, projection representation from orthonormal basis of V and isomorphism by unitary conjugation. Theorem 3.11 classifies simple graphs on \ensuremath{M_{2}} by m=0,1,2,3 quantum edges: SO(3) rotates any real m-plane of traceless selfadjoints to any other. Looped reflexive self-adjoint case interfaces with graph OS; not marked tuples.
\section{Finiteness, nuclearity, approximation and completions}
Nuclearity for an operator system depends on the tensor products being compared. Completely positive matrix approximations characterize $(\min,\max)$ nuclearity; exactness involves the left-injective tensor product; the double commutant expectation property involves a commuting tensor product comparison. Nuclearity of the C*-envelope is a weaker assertion in general than nuclearity of the system itself. The matrix ordering of a quotient, approximate lifting and exact lifting must also be distinguished. Matrix-dimensional bounds are meaningful when quantified over specified carrier sizes, but not as fixed universal tests.
The Smith--Ward problem historically asked whether every pair of selfadjoint operators admits a compact perturbation with full matrix range equal to its essential matrix range; it can be formulated in terms of lifting properties of three-dimensional operator systems. As of the December 2026 reference date, primary 2026 preprints report negative resolutions. We include the concrete negative model mechanism and independently relevant positive subclasses rather than repeat the prior open formulation. These recent results are reported with their explicit source versions and not as independently re-proved entire manuscripts.
\par\smallskip\noindent\cite{r38} (Theorem 3.1). UCP \ensuremath{\Phi}:S\ensuremath{\to}T is point-norm limit of UCP factorizations through matrices iff id\_R\ensuremath{\otimes}\ensuremath{\Phi} sends min to max CP for every OS R (suffices finite-dimensional). Use finite-dimensional dual positive identity tensor and max factorisation; approximate finite subsets with normalisation; converse via nuclearity of matrix factors and pointwise closure. Id case nuclearity, not exact finite representation.
\par\smallskip\noindent\cite{r4} (Proposition 2.3--2.5, Theorem 3.3 and Theorem 3.7). For interior zero of scalar matrix range, maximal/minimal k-order approximation inclusion-scaling parameters uniformly bounded and comparison via matrix-level Hausdorff distance. Bounding matrix convex sets between scaled balls establishes uniform estimates. LP equivalent to Hausdorff convergence of max-k matrix ranges, 1-exactness equivalent to min-k convergence; duality relates scaling constants and Calkin-map approximate lifting. Not exact equality at finite k or sharp generator special case.
\par\smallskip\noindent\cite{r17} (Proposition 4.2, Theorem 4.3, Proposition 4.4). Nuclear envelope implies (min,ess)-nuclearity. If S contains enough generating unitaries in A then equivalent to A nuclear; proof envelope of S\ensuremath{\otimes}min/ess B retains different minimal/maximal C* covers if A nonnuclear. Other nuclearities not implied by nuclear envelope, and ess does not generally preserve subsystem property.
\par\smallskip\noindent\cite{r3} (Theorem 6.6, Theorem 6.8, Theorem 11.5). For finite-dimensional S, LP iff \ensuremath{S^{d}} exact, dual min/er vs min/el; uses complete order duality of CP maps and quotient lifts in Lemma6.5. LP passes to quotient by null subspace via dual embeddings; SWP iff all dim3 systems exact/LP. The historical conditional analysis precedes the negative Connes embedding result and the subsequent Smith--Ward counterexamples discussed below.
\par\smallskip\noindent\cite{r40} (Proposition 3.5, Ex3.6, Theorem 4.3). Countable group containing \ensuremath{F_{2}} detects WEP by CP inclusion/retraction to C*(F\ensuremath{\infty}); with LLP characterises WEP. NC(n), n\ensuremath{\geq}3, tensor criteria via tridiagonal complete quotient \ensuremath{T_{n+1}} and nuclearity of tridiagonal graph system relative C* class. Historical CEP implications now negative, not unconditional WEP.
\par\smallskip\noindent\cite{r51} (Lemma1 proof, Theorem 2, Corollary 3). Four-dimensional S from n-unitary-generated A with nonliftable \ensuremath{\rho}:A\ensuremath{\to}Calkin in \ensuremath{M_{n+1}}(A); matrix corner generators in multiplicative domain recover *-homomorphism, so UCP lift on S would extend and compress to lift of \ensuremath{\rho}. Historical intermediate stage before Scherer 3D and Harris 2026 generalisation.
\par\smallskip\noindent\cite{r11} (Lemma3.1, Theorem 3.2, Theorem 4.1--4.2). Explicit S=span\{1,D,K\} in \ensuremath{M_{4}}(\ensuremath{C_{r}}*(\ensuremath{F_{2}})), D four distinct diagonal values; K labelled off-diagonal by generators and unit. Spectral corners recover matrix units and free group generators. Stinespring analysis forces subspace reducing for D,K, hence UEP. Noninvertible Ext class gives nonliftable Calkin image, yielding T=T1+iT2 whose full matrix range cannot equal essential matrix range after any compact perturbation. Negative SWP claimed in new preprint; S exact, fails LP, not a finite-matrix sharp generator example.
\par\smallskip\noindent\cite{r12} (Proposition 2.1, Theorem 2.4 proof, Theorem 3.1, Theorem 3.7, Theorem 4.2). For finitely generated A with n generating unitaries, build diagonal D and graph G in \ensuremath{M_{n+2}}(A) that generate full algebra and span a hyperrigid 3-dimensional system. Corners recover matrix units, Stinespring reducing condition controls extension; nonliftable homomorphism A\ensuremath{\to}Calkin yields nonliftable restriction by extension+compression. Any finite-dimensional non-LP T yields hyperrigid 3D non-LP/nonexact system inside \ensuremath{M_{n+2}}(\ensuremath{C_{u}}*(T)), n\ensuremath{\leq}2(dimT-1), using tensor-envelope comparisons. Also 3D nuclearity detector. This is a recent preprint.
\par\smallskip\noindent\cite{r70} (Theorem 2.8 proof, Theorem 3.3). If tuple OS has LP then its matrix range has Smith--Ward geometry: any tuple with that essential range has quotient OS complete-order isomorphic to given lifting OS. Maximal elliptical discs have SW geometry; this positive subclass survives general negative 2026 result. 
\par\smallskip\noindent\cite{r68} (Proposition 6.12, Proposition 6.13 proof). Three-dimensional Toeplitz and Fej\'{e}r--Riesz systems have DCEP via Haagerup extension and duality criteria; proper irreducible subsystem R\ensuremath{\subset}\ensuremath{M_{n}} lacks WEP because injective envelope is \ensuremath{M_{n}} and any UCP retraction fixing R must be identity by boundary theorem. Not all notions of OS nuclearity coincide.
\subsection{Comparing finite approximation properties}
Exactness, lifting, and the several nuclearity tensor comparisons answer different questions: quotient compatibility, existence of lifts, and identification of particular tensor orderings. Finite-level convergence of matrix ranges with scaling constants can reflect LP or exactness, but no assertion of eventual equality follows. The three-dimensional negative examples exploit nonliftable algebraic representations encoded in a very small system, rather than a simple failure of scalar geometry; this explains why the dimension of the linear span alone cannot control associative or lifting data. For fixed pairs of finite matrix carriers, the situation is different because the Choi matrix and finite matrix levels bound the size of an order test. The distinction is used throughout the decision-theoretic questions.
\section{Decision procedures and quantitative finite matrix tests}
For fixed concrete finite-dimensional systems, checking complete positivity of a specified linear map to $M_b$ requires only level $b$: if positivity fails, a violating vector in $\C^n\otimes\C^b$ can be compressed along its first-factor Schmidt support of dimension at most $b$. Thus a marked complete-order equivalence between systems concretely realized in $M_a,M_b$ is already determined by levels up to $\max(a,b)$, in both directions. This is not a uniform bound on arbitrary finite-dimensional abstract systems.
When all finite matrix coefficients are real algebraic (including real and imaginary parts), semialgebraic feasibility can be decided by real closed field quantifier elimination. No such statement follows without an effective description of coefficients or when carrier size is unbounded. Choi matrices give the exact finite-domain feasibility cone; optional requirements of sharpness or rank introduce polynomial constraints beyond SDP. Numerical approximate certificates must not be confused with exact algebraic decision.
An exact counterexample demonstrates the danger of assuming Arveson preserves sharpness. Take $S=\C I\subset T=M_2$ and the unique unital scalar map on $S$. Demand that both additional rank-one projections $p=(I+Z)/2$ and $q=(I+X)/2$ be sent to projections in $\C$, i.e.\ to $0$ or $1$. If a UCP extension $\Phi:M_2\to\C$ met the demand, both $p,q$ would be in its multiplicative domain. They generate $M_2$ (their mixed corner yields a matrix unit), forcing a unital *-homomorphism $M_2\to\C$, which cannot exist because the simple noncommutative algebra has no characters. Therefore even without range conditions, preserving all additional sharp labels can fail. This is a finite exact obstruction, not a claim of general undecidability.

For $T\subset M_n$, an extension of $\phi:S\to M_d$ to $T$ is UCP iff it is the restriction of a UCP map $\Phi:M_n\to M_d$; the forward implication is Arveson and the reverse is immediate. Choi's criterion \cite{choi} says the latter maps are characterized by positive Choi matrices $C_\Phi=(\Phi(e_{ij}))_{i,j=1}^n\succeq0$. The unit condition is $\sum_i \Phi(e_{ii})=I_d$; prescribed values of $\phi$ are linear conditions in its block entries. For an additional projection $p$ the requirement $\Phi(p)^2=\Phi(p)$ is a polynomial relation in those entries because positivity ensures self-adjointness. If a specified range inclusion is between images of projections, $\mathrm{ran}\Phi(p)\subseteq\mathrm{ran}\Phi(q)$ is equivalent to $(I-\Phi(q))\Phi(p)=0$. More generally range inclusions of two specified linear operators $A,B$ can be expressed by $\exists X:A=BX$ in finite dimensions; if the intended interpretation is closed supports of positive operators use that precise relation. Hence for rational finite matrix data, the literal sharp extension existence problem is decidable by real closed field quantifier elimination. When sharp images are fixed in advance the projection constraints are already satisfied; the feasibility becomes semidefinite plus any remaining linear range conditions. This describes a concrete test, not a polynomial-time bound or an exact geometric classification.

A structural strengthening via Stinespring is possible. Let $\Phi(a)=V^*\pi(a)V$. For a sharp projection $p$ with $\Phi(p)$ projection, the identity
\[
 V^*\pi(p)(I-VV^*)\pi(p)V
   =\Phi(p)-\Phi(p)^2=0
\]
forces $(I-VV^*)\pi(p)V=0$. The distinguished output subspace is therefore invariant under each such $\pi(p)$, and reducing because each is self-adjoint. Consequently the C*-algebra generated by all sharp inputs acts exactly on the output subspace as a representation. A necessary condition is existence of a unital representation of the subalgebra of sharp generators in $M_d$ with restrictions agreeing with the supplied values. Given that representation, one must extend other constrained inputs by a compatible UCP map satisfying requested range conditions. This separates the representation-theoretic part of the sharp-extension problem from the feasibility of remaining nonsharp data.

\par\smallskip\noindent\cite{r85} (Theorem 3.2 proof, Corollary 3.5). Max cb norm r\_k(\ensuremath{M_{n}}) for unital k-positive maps from arbitrary OS is (2n-k)/k for 1\ensuremath{\leq}k\ensuremath{\leq}n. OMI\ensuremath{N^{k}} identity and decomposition optimization using unitary-symmetric Choi twirl, two-line linear optimization. Opposite-direction d\_k bound; d\_1=n differs. Finite-level cone tests are quantitatively distinct from CP.
\section{Duality with matrix convex and noncommutative state spaces}
Matrix state duality describes operator systems as continuous matrix affine functions on their matrix state spaces. It is a contravariant equivalence with the correct category of compact matrix convex sets, not merely a bijection of scalar convex bodies. For a finite-dimensional system the familiar matrix-state description uses levels $n<\infty$; the more general nc version uses operator-valued points with larger cardinalities and carefully specified topologies. The correct duality allows descriptions of boundary representations, noncommutative simplices, and constraints on morphisms via the corresponding affine maps.
The nc Choquet simplex property is a property of the entire nc structure. Its relation with C*-systems (the bidual carries a compatible algebra multiplication) is different from the condition of being the matrix states of a C*-algebra already. A finite-dimensional nc simplex is strong enough to recover the algebraic type, but a generic operator system is not an nc simplex. The real variant of the duality requires conjugation and complexification, not simply restriction to real scalars in a previously complex theory.
\par\smallskip\noindent\cite{r14} (Theorem 1.1, proof, Corollary 2.2 and Proposition 2.3). Operator system with operator-space predual embeds as weak* closed unital subsystem by weak* homeomorphic complete isometry. Normal states weak* dense at each matrix level via separation; Ruan-style norming maps reconstructed as finite-dimensional module amplifications. Banach-space predual alone insufficient, predual uniqueness may fail.
\par\smallskip\noindent\cite{r41} (Theorem 6.1.9, Corollary 6.2.1 and Theorem 6.2.3--4). Nc extreme point iff evaluation representation irreducible and unique representing map; equivalent pure/maximal. Finite nc convex combination gives CP representing map, uniqueness forces evaluation, irreducibility forces scalar-isometric coefficients. Boundary representations norm all matrix levels and recover minimal C* cover. Nc sets include operator-sized levels, not necessarily finite matricial extreme sufficiency.
\par\smallskip\noindent\cite{r73} (Theorem 6.2 proof, Corollary 6.6). Compact nc convex K is nc simplex iff A(K) is a C*-system (bidual completely order isomorphic to W*-algebra). Unique nc Choquet maximal map gives normal conditional expectation and Choi--Effros multiplication; converse extends via C*-system structure. Finite-dimensional A(K) then actually C*-algebra up to complete order, not same as all finite-dimensional OS.
\par\smallskip\noindent\cite{r80} (Theorem 3.9 and Theorem 4.1--4.2 proof). For real compact nc set K, complexification of affine function OS identifies with A(K\_c), real fixed points under conjugation. Evaluation establishes duality between closed real OS and real compact nc convex sets via compatible complexification and compression maps. Real/complex distinction essential; not simply real restriction of scalar state space.
\par\smallskip\noindent\cite{r83} (Theorem 3.4, Corollary 4.8 proof). Canonical basis-dual map SOH\ensuremath{\to}SO\ensuremath{H^{d}} complete order isomorphism with quantitative cb bounds; selfdual matrix cone test via positive block-matrix norm inequalities. Basis normalization and designated order unit matter; self-duality not generic OS property or nuclearity.
\section{States}
A scalar state on $S$ is a positive normalized linear functional; positivity into $\C$ is automatically complete positivity. Its restriction to effect interval $[0,1]_S$ takes values in $[0,1]$, and a finite family of positive effects summing to the unit defines a probability distribution. Yet a state on a system may extend to many states on the cover, yielding different probabilities for products not in the system. Matrix states are the higher-dimensional UCP maps into $M_k$: their evaluations on conic constraints retain noncommutative information. Positivity of a map into the scalar field and positivity at higher levels need not coincide for maps to noncommutative targets.
\section{Probability and information retained by effects}
For example the scalar states of $\mathrm{span}\{I,X,Y,Z\}$ for a qubit are parametrized by the Bloch ball. The transpose preserves that ball as a real affine involution but is not CP. In an operational experiment ancillary correlations distinguish the two. Unitality is essential in treating these maps as transformations of normalized probabilities. The state space of a dual operator system with a chosen order unit is not an unspecified trace class: choosing an order unit corresponds to a reference faithful scalar state.
\par\smallskip\noindent\cite{r49} (Theorem 6, Corollary 8). Mapping cones (closed convex positive-map cones invariant under left/right CP composition) correspond uniquely to super-homogeneous OS structures on \ensuremath{M_{n}} with associated n-level cone given by Choi matrices. Right-CP invariance gives general OS counterpart, dual adjoint cone describes CP maps in reverse direction. Choi duality and compression closure; not arbitrary cone of maps without invariance.
\par\smallskip\noindent\cite{r50} (Theorem 3.3, Theorem 3.5 and Proposition 3.6). For real operator space E and real C* A, commuting-representation tensor norm \ensuremath{\Delta} equals maximal tensor norm in real universal C*-algebra cover; complexification and realification identify with complex norm, \ensuremath{\Delta}=\ensuremath{\delta} factorisation norm. Finite-rank real decomposable maps approximately factor through real matrices with controlled norms. Not a statement for arbitrary nonlinear sharp projection operations.
\section{Measurements, dynamics and simultaneous dilation}
A POVM on $S$ is a finite list $E_a\in S^+$ with $\sum E_a=I$. A projective measure additionally requires $E_a^2=E_a$ in a surrounding algebra, a property absent from the abstract linear signature unless the sharp marks are supplied. Single POVMs admit a sharp dilation. Several POVMs may fail joint measurability even if each is individually dilatable. In the matrix jewel construction the universal classical outcome algebra has dimension equal to the product of outcome counts; UCP extension of a coordinate map to that algebra gives precisely a joint POVM from the images of coordinate indicators. This is a different operator-system extension problem from obtaining a common sharp representation of overlapping charts.
\par\smallskip\noindent\cite{r65} (Theorem 5.3 proof, Theorem 5.7). Scalar diamond inclusion iff E\_i effects; all-level inclusion iff jointly measurable binary effects; at level k iff all k-dimensional isometric compressions jointly measurable. UCP map on sign-coordinate OS extends to commutative algebra; images of indicator basis give joint parent POVM. Noise scaling gives compatibility region. Distinguish joint POVM from commuting sharp PVM and separate edges from global compatibility.
\par\smallskip\noindent\cite{r66} (Theorem 5.2 proof, Remark5.3). Arbitrary finite outcomes k\_i: inclusion of universal matrix jewel into pencil centred at effects is equivalent to joint POVM. UCP maps on coordinate OS extend to product-outcome commutative algebra; positivity and normalization of \ensuremath{\delta}-indicator images exactly joint marginals. For target Md, level d sufficient for all levels; not dimension-independent universal threshold.
\par\smallskip\noindent\cite{r91} (Theorem 16, Appendix A alternative proof). Quantum magic squares size n\ensuremath{\geq}3 over \ensuremath{M_{2}} can fail dilation to any quantum permutation matrix. Construct explicit noncommutative positivity obstruction; appendix uses nonprojective Arveson extreme point and defect. Rows/columns each POVM but simultaneous PVM dilation is strictly stronger.
\par\smallskip\noindent\cite{r20} (Theorem 4 proof, Theorem 6). Continuous UCP semigroup on a matricial system extends to finite-dimensional injective envelope, using compatible resolvent family and compactness of finite-dimensional extension sets; invertible group extends uniquely by rigidity and yields automorphisms. Finite dimensionality used, not arbitrary normal infinite-dimensional systems.
\subsection{Sequential observations and coherent reconstruction}
A standard sequential product of two effects in a C*-algebra is $a\circ b=a^{1/2}ba^{1/2}$. Its associativity is not assumed; any iteration has a prescribed bracketing. This palindromic sandwich is invariant under transpose and can fail to reveal multiplication orientation. The following results summarize a separately verified unpublished reconstruction analysis (\cite{hig18}); we include the mathematical mechanisms because they identify two different residual questions of operator-system classification. No priority is claimed for classical two-projection, envelope or moment theory.
Consider $S_A=M_2$, and $S_B=\{(a,a^{\mathsf T}):a\in M_2\}\subset M_2\oplus M_2$, marked by the three Pauli projections. The scalar order and the full scalar state spaces correspond: any state on the direct sum restricts to a density of $M_2$ after transposing the second density, and every density $\rho$ extends by the state $(b,c)\mapsto(\mathrm{Tr}(\rho b)+\mathrm{Tr}(\rho^{\mathsf T}c))/2$. This extends to all sequential effect expressions because transpose commutes with positive square roots and reverses the palindromic product. But in the second system $j(X)j(Y)-ij(Z)=(0,-2iZ)$ and multiplying by $j(Z)$ supplies a central summand idempotent after rescaling. The generated algebra is therefore $M_2\oplus M_2$, unlike $M_2$, and both generated algebras are the C*-envelopes by their containing enough unitaries. This is stronger than the simple transpose example: the abstract generated algebras themselves differ. The distinction is already witnessed by the order-two partial transpose of the Bell projection.
\subsection{Explicit classification of two binary marks}
We first recall the classical two-projection angle representation (\cite{RS}). For arbitrary projections $P,Q$, the central contraction $T=I-(P-Q)^2$ decomposes the irreducible representations into four possible scalar characters $\Gamma\subset\{\pm1\}^2$ of $X=2P-I,Y=2Q-I$ and angle blocks
\[
P(t)=\begin{pmatrix}1&0\\0&0\end{pmatrix},\qquad
Q(t)=\begin{pmatrix}t&\sqrt{t(1-t)}\\\sqrt{t(1-t)}&1-t\end{pmatrix},
\quad t\in K\subset(0,1).
\]
In an irreducible representation the central contraction is scalar $tI$. Its projection corners give $PQP=tP$, $P'QP'=(1-t)P'$ and $PQP'Q P=t(1-t)P$, with the converse equality on $P'$. For $0<t<1$ these give unitary identification of both corners, and irreducibility makes their multiplicity one. At the endpoints the off-diagonal vanishes and scalar characters result. The set $K$ is relatively closed: convergence of angle parameters gives convergence of every polynomial evaluation, bounded by the original norm, hence a representation at the limit; accumulation at 0 or 1 forces both appropriate endpoint characters. All irreducibles together determine the norm. It follows that the pair $(\Gamma,K)$ is a complete invariant of the marked generated algebra, not of its chosen representation multiplicities.
For $S=\mathrm{span}_{\C}\{I,X,Y\}$ the support function of scalar states is
\[
 h(b,c)=\max\left\{\max_{(\epsilon,\delta)\in\Gamma}(b\epsilon+c\delta),
              \sup_{t\in K}\sqrt{b^2+c^2+2bc(2t-1)}\right\},
\]
where empty terms are omitted. The function detects marked linear dependencies as well as order, since positivity of $aI+bX+cY$ is equivalent to $a\ge h(-b,-c)$.
\begin{theorem}[Scalar-order visibility for two projected marks]
Two pairs have the same marked scalar order iff their $\Gamma$ agree, and the following conditions hold. If all four characters occur, there are no further requirements. Otherwise either both have no interior angle parameters, or both have an interior part; in the latter case $\sup K$ agrees unless both same-sign characters occur, and $\inf K$ agrees unless both opposite-sign characters occur.
\end{theorem}
\begin{proof}
The sign direction $(\epsilon,\delta)$ has support value 2 precisely when the corresponding character occurs: only that character or an interior spectrum accumulating at the respective endpoint can reach 2; the latter forces the same character. If a corner is missing, its direction distinguishes absence of any interior spectrum (support at most zero) from presence (positive support). Missing same-sign corners give support $2\sqrt{\sup K}$, missing opposite-sign corners give $2\sqrt{1-\inf K}$. Conversely for $bc>0$ the generic expression increases in $t$, and for $bc<0$ it decreases; both relevant corners, when present, dominate all generic terms by $|b|+|c|$. When $bc=0$ every generic term is the same. This proves necessity and sufficiency.
\end{proof}
The exact recovery at matrix level two is more than recovering extrema. Kiri's general $N$-subhomogeneous operator-system theorem \cite{Ki} already ensures level-two determination of these subhomogeneous systems; the following elementary argument gives the particular explicit pencil and witnesses.
\begin{proposition}[Detecting the interior parameter]
Fix $t_0\in(0,1)$, $u_0=2t_0-1$, and $\zeta=u_0+i\sqrt{1-u_0^2}$. Then $\|X+\zeta Y\|=2$ iff $t_0\in K$. Thus equality of marked order through level two is equivalent to marked *-isomorphism of $C^*(I,P,Q)$.
\end{proposition}
\begin{proof}
At the generic angle block $u=2t-1$, the squared norm is
$2+2(u u_0+\sqrt{1-u^2}\sqrt{1-u_0^2})$, by multiplying the two conjugate factors and using the Pauli commutator. The parentheses are the dot product of two upper semicircle unit vectors and attain 1 only at $t=t_0$. The four character values are strictly below 4. Relative closedness of $K$ and compactness of its closure yield strict separation when the interior point is missing. The block pencil with diagonals $\lambda I$ and off-diagonal $X+\zeta Y$ is positive iff $\|X+\zeta Y\|\le\lambda$, by the Schur complement. So all interior points and all scalar characters are recovered at level two.
\end{proof}
In a finite faithful representation of dimension $d$, one has $|\Gamma|+2|K|\le d$. With $d\le5$, the scalar classification recovers the full invariant: for at most one character there are at most two generic points and both endpoints visible; for two or three characters there is at most one interior point with at least one visible endpoint; for four characters there is no interior point. In dimension six the sets $\{1/4,3/4\}$ (one repeated representation) and $\{1/4,1/2,3/4\}$ have the same scalar order and equal marked ranks. Their envelopes differ; at $\zeta=i$ the first squared norm is $2+\sqrt3$, the second 4. The pencil with $\lambda=39/20$ separates them. This proves the exact minimum common ambient dimension six within two sharp marks, including the case of unequal ambient dimensions bounded by six, and leaves classifications with other labelled incidence relations open.
\subsection{Finite history horizons and exact positive reconstruction}
No universal finite number of observed word moments depending only on $\dim S$ suffices, even at faithful states. For a fixed $n$, take the common endpoint masses at $1/4,3/4$ and distribute the remaining weights over even or odd equally spaced interior nodes with binomial weights of total degree $2n+2$. The alternating finite difference of every polynomial through degree $2n+1$ vanishes. The two faithful measures match all those polynomial moments while differing in support sizes. In each angle block the trace of a word in $P,Q$ reduces by idempotency and trace cyclicity to powers of $t$ (an alternating word of length $2k$ has trace $t^k$). Thus the measures give equal bounded-degree complex word moments even after inserting a fixed density $I+\eta X$ or $I+\eta Y$ with $0<\eta<1$. These states separate $S$ together with the trace. The systems have distinct generated algebras but agree on all specified sharp histories through the bound. A fixed infinite interval-angle model can match every finite list of continuous expression expectations by replacing the continuous measure part with an atomic measure via finite-dimensional Carath\'eodory; preserve the endpoints to keep scalar order. This does not imply equality for an uncountable family of all effects tested simultaneously.
Conversely additional oriented coherent data determine multiplication. For words $u,v$ define $q(w)=\omega(w^*w)$ at a faithful state $\omega$ of the generated algebra. The four values $q(u),q(v),q(u+v),q(u+iv)$ recover $\omega(u^*v)$ via complex polarization, with imaginary cross term $-2\operatorname{Im}\omega(u^*v)$. These are additional coherent experiments, not ordinary sequential effects. They determine every word moment and hence the norm of any formal polynomial by
\[
\|f\|=\lim_{n\to\infty}\omega((f^*f)^n)^{1/(2n)} .
\]
The upper bound follows from the order inequality, and the lower uses a nonzero positive continuous spectral function supported within $\varepsilon$ of the top of the spectrum of $f^*f$, to which the faithful state gives positive weight. Equality of all recovered polynomial norms is necessary and sufficient for a marked *-isomorphism by substitution on the dense polynomial algebras and completion. Equality of raw state moments is stronger than equality of norms unless the states are themselves marked in the isomorphism.
For a faithful word Gram matrix $G_r=(\omega(u^*v))_{|u|,|v|\le r}$ its kernel is precisely the formal word relations up to degree $r$. A flat step $\rank G_{r+1}=\rank G_r$ implies the span of words through degree $r$ is invariant under all generators, hence equals the generated algebra. If its dimension is $D$, the first flat step has $r\le D-1$; equality of formal nullspaces through $r+1$ characterizes marked *-isomorphism against any other candidate, including infinite-dimensional candidates. Indeed equality forces their flatness too and the same basis words; the relations for multiplying by generators reconstruct the left multiplication matrices and therefore all structure constants. Coherent degree $2D$ suffices in this finite reference situation. This argument concerns actual faithful Gram observations, not a truncated positive functional without a model; flat extension for truncated moments in other settings has distinct hypotheses \cite{PNA,BK}.
\subsection{Single measurement, joint measurement and sharp gluing}
A Naimark dilation of one POVM uses a compression of projections; the product-outcome model requires simultaneous compatibility and therefore a single common CP extension. A magic-square family illustrates that row and column normalization is not a sufficient condition for a joint sharp permutation model. The reconstruction of marked algebras from faithful coherent word moments uses yet more data: not only each effect and its scalar order, but the generated products as seen from a faithful norming state family. The different proof mechanisms account for both the applicability and the limitations of the level-two, graph and word-Gram results.
\section{Composition and tensor products}
For two systems $S,T$, the spatial realization in $B(H\otimes K)$ defines the minimal matrix cones independently of concrete embeddings. The maximal matrix cones are Archimedeanizations of sums of scalar compressions of positive elementary matrix tensors. The commuting product tests UCP maps with commuting ranges. These are distinct for general systems, and the max tensor need not be inherited under arbitrary complete-order inclusions. The order convention is $C_n^{\max}\subseteq C_n^c\subseteq C_n^{\min}$; equivalently the ordering of structures reverses cone inclusion. For unital C*-algebras the commuting and maximal structures agree with the maximal algebraic tensor.
A functional on a tensor product is a joint matrix-positive state in the chosen model. Bipartite joint positivity is not an intrinsic property of the algebraic tensor alone. The differences among min, commuting and max structures are a core research issue, with direct consequences for quantum correlation sets.
\par\smallskip\noindent\cite{r1} (Theorem 4.4, Theorem 4.6). Minimal tensor cones defined by matrix-valued UCP tests coincide with induced cones in B(H\ensuremath{\otimes}K) for arbitrary complete order embeddings. The proof uses finite-rank compressions to test positivity of finite sums, extension of UCP maps; associativity from Hilbert tensor product. Does not assert min=max.
\par\smallskip\noindent\cite{r22} (Theorem 3.1, Section 3.3, Corollary 4.1). Graph product map defined multiplicatively on reduced centred words of vertex UCP maps with adjacent commuting images; prove positive definite kernel using word combinatorics and Schur complement/induction. State-preserving reduced graph product version via compatibility. Not arbitrary amalgamations over nontrivial common subsystem or product-order tests.
\par\smallskip\noindent\cite{r27} (Theorem 6.2, Theorem 6.3 and 6.5). For finite classical label sets but quantum channel matrix inputs/outputs, QNS correlations correspond to states on max tensor product of designated operator systems, commuting to c, approximate quantum to min. Choi matrix no-signalling constraints give positive element in dual min tensor; duality yields max state; GNS for commuting cover. Distinct correlation models, not all tensor products equal.
\par\smallskip\noindent\cite{r88} (Theorem 5, Corollary 6 proof, Section5). Equality of min/max tensor norms on full free-group C* algebras all finite ranks iff complete isometry of min/commuting max on all NSG dual systems. Conditional CEP implies equality of correlation sets by tensor comparison. Historical theorem remains equivalence; negative CEP means not universally equal, distinguish unclosed q from qa.
\section{Application in quantum information}
A channel in the Heisenberg convention is UCP; its Banach dual sends states in the opposite direction and preserves normalization. Complete positivity exactly ensures arbitrary finite ancillary extensions preserve positivity. A quantum error-correction code can be viewed as a system of jointly recoverable observables; recovery on a subspace of the observable space is distinct from preserving every matrix element of the carrier.
The graph operator-system model of a quantum channel records adjacency through overlaps of Kraus operators, while a contextuality OS records the relations of measurement labels. Their interplay with nonlocal games uses tensor products of systems or representations of universal C*-algebras. An unfaithful collapse of the matrix-order structure can change the admissible models but does not automatically change every coding invariant.
\par\smallskip\noindent\cite{r10} (Proposition 7.11 proof, Theorem 7.7 and Proposition 7.5). Finite H, symmetric reflexive quantum relations on End(H) correspond to operator systems; construct subspace projector with symmetry, unit and closure equations. Graph morphism structure is extra and not given by arbitrary UCP maps.
\par\smallskip\noindent\cite{r16} (Proposition 2.3, Theorem 2.7, Theorem 4.6). Classical chromatic number by states on commutative tensor system, sync/edge zeros force deterministic colouring in support. Commuting tensor state extends to universal free-product C*-covers, GNS gives commuting PVMs with exact zeros. Vectorial 2-colouring iff ordinary 2-colouring for connected graphs by alternating the two labels. Distinguish commuting, spatial and approximate models.
\par\smallskip\noindent\cite{r54} (Theorem 3.13 proof). The abelian-projection corner $ap(S)$ lies in the antiblocker $cp(S)^\sharp$, which lies in $fp(S)^\sharp$; independent and clique projections P,Q have Tr(PQ)\ensuremath{\leq}1 by orthogonality constraints on rank-one operators and case split on overlapping vectors. Noncommutative graph = concrete OS in matrix algebra; bounds not ordinary graph equality or all OS tensor norms.
\par\smallskip\noindent\cite{r59} (Proposition 3.1 and Theorem 3.2 proof). Synchronous winning vector graph homomorphism correlation gives CP map on matrix unit basis by correlation coefficients; Choi positivity via Gram array; forbidden entries zero enforce graph pattern and trace preservation on graph system. Also applies to l,q,qa,qc as subclasses. No unrestricted converse or finite-dimensional decision result.
\par\smallskip\noindent\cite{r60} (Theorem 2.1, Theorem 4.2, Theorem 6.3--6.4 proof). Graph OS C*-nuclear iff graph 2-chordal: excludes induced complements C6/P6, cycles n\ensuremath{\geq}5, K2,3, K2,2,2, disjoint 2K1+P4. Positive completion and clique-sum/blowup argument; K2,2,2 nonnuclearity via cyclic permutation average and Fourier diagonalization to nonnuclear Namioka--Phelps space. This is a recent preprint. Distinct from min=max requiring ordinary chordality.
\par\smallskip\noindent\cite{r92} (Theorem 6.7 proof, Lemma4.10). For given strategy type loc,q,qa,qc,ns, quantum game homomorphism and quasi-homomorphism form quasi-orders, isomorphism equivalence. Compose correlation arrays with sums preserving no-signalling and perfect strategy support. Universal magic-square OS coordinate transpose automorphism from UCP universality. Not categorical ordinary graph homomorphism or claim all types collapse.
\par\smallskip\noindent\cite{r93} (Theorem 5.1 proof, Corollary 5.2). Perfect qc strategy for imitation game corresponds to tracial state on game C*-algebra with projections encoding questions/answers; use GNS left-right multiplication commuting representations, and imitation-game determinism to extract trace. General games without imitation property excluded.
\par\smallskip\noindent\cite{r94} (Theorem 3.15 and Theorem 3.19 proof locus). TRO/Morita equiv irreducibly acting quantum graphs iff full pullbacks of common quantum graph; stronger simultaneous algebra equivalence uses faithful UCP maps and Kraus TRO bimodule. Explicit \ensuremath{M_{7}}/M12 pullbacks illustrate equivalence not equal dimension. Scope finite-dimensional, irreducibility for first theorem; recent preprint.
\par\smallskip\noindent\cite{r96} (Proposition 4.1, continuation Section4). All POVM effects in correctable algebra admit same recovery channel; linearity yields OS of simultaneously correctable effects, and compressing correctable algebra to subspace gives correctable systems via restriction and channel composition. Distinguish recoverable OS from compatible effects or algebra of individually correctable projections.
\par\smallskip\noindent\cite{r99} (Theorem 2.22, Proposition 2.23 proof). Operator-reflexive bimodule over masa corresponds to measurable relation; when system, measurable graph. Finite-dimensional quantum relations over von Neumann algebra correspond to left ideals/projections in M\ensuremath{\otimes}\ensuremath{M^{op}} via block matrix algebra action and decomposition into matrix blocks. The atomic case not arbitrary measurable model; strengthens graph OS relation viewpoint.
\section{Comparison with other quantum structures: a three-layer gluing theorem}
Here we describe a precise entire graph family from a recent independently verified unpublished investigation \cite{hig24}. It compares qualitative projection diagrams, matrix-order systems and associative charts without changing the underlying marked overlaps or weakening the meanings of their morphisms. This is not a classification of general orthomodular diagrams. For the separate orthomodular embedding question see \cite{hig8}. Positive completion methods, including chordal completion criteria, are classical \cite{GJSW}; Clifford representations over Gram data are likewise established \cite{PV}. The new scope-limited comparison is the edge-witness SDP and its exact separation from the single sharp Gram test, not priority for those established ingredients.
\subsection{The exact problem class}
The binary-chart investigation asks for a common interface theory for finite diagrams in the following three senses: weak order-reflecting orthomodular gluing, completely order-reflecting operator-system gluing, and faithful gluing of fixed concrete $C^*$-algebras. It requests comparison maps, tree recovery, and a genuinely shared or contrasting one-cycle obstruction, preserving the difference between weak, strong, completely positive and multiplicative maps. We solve these requirements for an explicit entire finite-graph family of binary interfaces and two-context charts; arbitrary local $C^*$-algebras, arbitrary operator systems and effect algebras are outside its complete classification.

Let $G=(V,E)$ be a finite simple graph with at least one vertex. Each vertex has a marked two-outcome algebra $D_i=\C^2$, with unit and distinguished symmetry $x_i$ (eigenvalues $+1,-1$). For each edge $ij$ fix a real number $g_{ij}$ with $|g_{ij}|<1$. Its local chart is $A_{ij}=M_2(\C)$, containing the two prescribed symmetries
\[
 x=\sigma_z,\qquad y=g_{ij}\sigma_z+\sqrt{1-g_{ij}^{2}}\sigma_x,
\]
in an arbitrary fixed orientation of the edge. Here $\sigma_x,\sigma_y,\sigma_z$ are the usual Pauli matrices. Both squared identities and
\[
 xy+yx=2g_{ij}I
\]
hold. The inclusions of $D_i,D_j$ send their marked symmetry to $x,y$. The corresponding operator system is $S_{ij}=\operatorname{span}_{\C}\{I,x,y\}$ with the inherited matrix cones of $M_2$. Its marked projection logic comprises $0,I,(I\pm x)/2,(I\pm y)/2$. The latter is the horizontal sum of the two four-element Boolean blocks, because the four distinct rank-one rays in a qubit are incomparable and each has its specified complement. The interfaces are the vertex Boolean blocks. Isolated vertices are included as their own two-outcome charts.

There are three precise feasibility tests:
\begin{enumerate}
\item[\textbf{P}] A weak order-reflecting projection realization of the \emph{qualitative} union of these marked projection diagrams, identifying the interfaces.
\item[\textbf{S}] A common operator system in $B(H)$ with unital complete-order embeddings of all edge systems and the vertex interfaces, agreeing literally on the interface maps. The images of their marked sharp effects need not remain projections.
\item[\textbf{C}] Faithful unital $*$-representations of every fixed local chart in one $B(H)$ agreeing on the entire vertex algebras. The marked symmetries remain sharp.
\end{enumerate}
Faithfulness here is local unless a separate cross-vertex condition is expressly imposed. No arbitrary meet/join preservation outside the weak logic is asserted. No transition probability is a primitive of \textbf{P}. We will also treat exact intersections and complete cross-order reflection separately.

\subsection{The sharp Gram completion theorem}
For an edge matrix define the partial real symmetric matrix $K$ by $K_{ii}=1$ and $K_{ij}=K_{ji}=g_{ij}$ on edges, leaving other entries unspecified.

\begin{lemma}[Explicit Clifford model]\label{lem:cliff}
Given finitely many real vectors $t_i$ in $\R^r$ there exist finite-dimensional Hermitian operators $\Gamma(t_i)$, depending real-linearly on $t_i$, with
\[
 \Gamma(u)\Gamma(v)+\Gamma(v)\Gamma(u)=2(u\cdot v) I.
\]
The representation can be chosen so that all distinct monomials in the underlying Clifford generators are linearly independent.
\end{lemma}
\begin{proof}
Enlarge the Euclidean space to even dimension $2k\ge\max(r,2)$. On $(\C^2)^{\otimes k}$ take generators
\[
 \Gamma_{2j-1}=\sigma_z^{\otimes(j-1)}\otimes\sigma_x\otimes I^{\otimes(k-j)},\qquad
 \Gamma_{2j}=\sigma_z^{\otimes(j-1)}\otimes\sigma_y\otimes I^{\otimes(k-j)} .
\]
They are selfadjoint symmetries and anticommute for distinct indices, by the Pauli identities. Linearity proves the anticommutator formula. The product of any nonempty subset of distinct generators has trace zero: for a product of even length conjugate by an included generator, and for an odd length conjugate by an omitted generator (one exists because the total number is even). In either case the sign reverses. Products over different subsets are Hilbert--Schmidt orthogonal, because their adjoint products reduce up to a phase to a nonempty subset word. The empty word is the identity. Thus the distinct monomials are independent, including grades zero, one and two; the even extension avoids degeneracies due to collapsing odd Clifford volume elements.
\end{proof}
Two selfadjoint symmetries $X,Y$ satisfying $XY+YX=2gI$, $|g|<1$, define a faithful unital representation of $M_2$ with the specified generators. Indeed $Z=(Y-gX)/\sqrt{1-g^2}$ is a selfadjoint symmetry anticommuting with $X$. For $p=(I+X)/2$ and $q=I-p$ the off-diagonal operators $pZq,qZp$ are partial isometries with products $p,q$, respectively, because $Zp=qZ$. Both $p,q$ are nonzero, since a unitary anticommutes with $X$. These four matrix units realize a unital copy of $M_2$. Conversely the stated Pauli pair generates it. We will use this elementary observation also for any ordered orthonormal pair of Clifford vectors.

\begin{theorem}[Sharp gluing]\label{thm:C}
The test \textbf{C} holds if and only if $K$ admits a real positive semidefinite completion $K^*\succeq0$. Whenever it holds, it has a finite-dimensional solution of Clifford type.
\end{theorem}
\begin{proof}
A faithful common representation supplies marked selfadjoint symmetries $X_i$ on a nonzero Hilbert space. For any state $\omega$ on its generated unital algebra, the real matrix $K^*_{ij}=\operatorname{Re}\omega(X_iX_j)$ is positive semidefinite since the squared expectation of $\sum_i c_i X_i$ is nonnegative for real $c_i$. Its diagonal is one and its edge values are forced to be $g_{ij}$ by the anticommutator formulas. Conversely factor a positive semidefinite completion as a Gram matrix of real unit vectors $n_i$. In Lemma~\ref{lem:cliff} choose $X_i=\Gamma(n_i)$. Every edge now satisfies its defining pair identities, and the matrix-unit argument gives the required faithful local $*$-representations. They agree on the vertex symmetry, hence on all of the vertex algebra. Isolated vertices can be realized by the same construction. The carrier dimension is at most $2^{\lceil\max(\rank K^*,2)/2\rceil}$.
\end{proof}
For comparison, \textbf{P} always holds. The entire abstract projection diagram is the horizontal sum of the vertex Boolean blocks (only the within-block orthosums are prescribed). Choose any pairwise nonparallel and nonantiparallel list of unit Bloch axes in $\R^3$ and their rank-one projections in $\C^2$. They give a faithful order-reflecting representation of the whole horizontal sum. This uses the abstract qualitative diagrams, not the original pairwise overlaps: it does not claim to retain a specified transition probability after forgetting multiplication.

\subsection{Exact matrix-order feasibility on every finite graph}
For each edge $e=\{u,v\}$ consider separately a real symmetric unknown $R^{e}$, with constraints
\begin{equation}\label{eq:SDP}
 R^e\succeq0,\qquad R^e_{ii}\le1,\qquad R^e_{uu}=R^e_{vv}=1,
 \qquad
 \begin{pmatrix}
 1-R^e_{ii}&g_{ij}-R^e_{ij}\\
 g_{ij}-R^e_{ij}&1-R^e_{jj}
 \end{pmatrix}\succeq0\quad(ij\in E).
\end{equation}
In particular the diagonal conditions on $e$ force $R^e_{uv}=g_{uv}$. The unknowns for distinct edges are independent; there is no demand that the different witnesses coincide. All constraints are linear matrix inequalities. If there are no edges the test is vacuous; isolated vertex charts will be dealt with below.

\begin{lemma}[Contractions of a two-generator spin plane]\label{lem:ucp}
Fix unit real vectors $u,v$ spanning a two-plane with $u\cdot v=g$, $|g|<1$, and consider their two Pauli symmetries in $M_2$. Suppose real target vectors $a,b$ satisfy
\[
 \begin{pmatrix}1&g\\g&1\end{pmatrix}-
 \begin{pmatrix}\|a\|^2&a\cdot b\\a\cdot b&\|b\|^2\end{pmatrix}\succeq0 .
\]
Then there is a UCP map from $M_2$ to the finite Clifford model of the target real vector space, sending the two source marks to $\Gamma(a),\Gamma(b)$. If the two target diagonals are one and the off-diagonal is $g$, this map can be chosen a faithful unital $*$-representation.
\end{lemma}
\begin{proof}
The unique real linear map of the source plane sending $u,v$ to $a,b$ is a contraction by exactly the displayed inequality applied to all real coefficient pairs. Extend the target range to a two-plane if its dimension is zero or one (the even extension in Lemma~\ref{lem:cliff} allows this). Choose singular-vector bases in both two-planes, so the contraction is diagonal with singular values $s_1,s_2\in[0,1]$. Even for a signed or orientation-reversing map the basis choices make singular values nonnegative; either ordered orthonormal pair represents two anticommuting symmetries and needs no fixed orientation. In these bases write the source symmetries as $U,V$. For a symmetry $W$ define the UCP dephasing map
\[
 D_{W,t}(z)=\frac{1+t}{2}z+\frac{1-t}{2}WzW,\qquad 0\le t\le1 .
\]
It fixes $W$ and scales any symmetry anticommuting with it by $t$. Thus the composition of $D_{V,s_1}$ and $D_{U,s_2}$ sends $U\mapsto s_1U$, $V\mapsto s_2 V$ including zero singular values. Compose this with the faithful matrix-unit representation carrying $U,V$ to the target orthonormal Clifford symmetries. Linearity yields the desired images for the two original marked vectors. If the displayed difference is zero, the contraction is an isometry, the singular values both equal one, and this is just the faithful $*$-representation.
\end{proof}

\begin{theorem}[Complete-order graph criterion]\label{thm:S}
The test \textbf{S} is equivalent to feasibility of \eqref{eq:SDP} for every edge $e$. If it holds, there is a finite-dimensional common carrier.
\end{theorem}
\begin{proof}
First suppose there are common local complete-order embeddings. Write their shared symmetry images as selfadjoint contractions $T_i$. On the image of one selected edge system $S_e$ its inverse map to the original $S_e\subset M_2$ is UCP. By Arveson's extension theorem \cite{arv}, extend this inverse to a UCP map $\psi_e:B(H)\to M_2$. Its compositions with every local embedding give compatible UCP maps into $M_2$. Write $Z_i=\psi_e(T_i)$. For any matrix-algebra state $\rho$ set $R^e_{ij}=\operatorname{Re}\rho(Z_iZ_j)$. Positivity of squares gives $R^e\succeq0$, and $Z_i$ are contractions, so $R^e_{ii}\le1$. For the selected edge its inverse gives the original two symmetries and squared identities; thus its endpoint diagonals are one. For any edge $ij$ its composed UCP map has domain $S_{ij}\subset M_2$; extend it by Arveson to all of $M_2$. For real $\alpha,\beta$ the Schwarz inequality gives
\[
 (\alpha Z_i+\beta Z_j)^2
 \ \le\ \phi\big((\alpha x+\beta y)^2\big)
 =(\alpha^2+\beta^2+2g_{ij}\alpha\beta)I.
\]
The positive expectation $\rho$ is exactly the remaining pair of matrix inequalities in \eqref{eq:SDP}. This establishes necessity, without assuming any of the common images $T_i$ sharp.

For sufficiency choose a feasible $R^e$ for each edge. Write it as the Gram matrix of vectors $t_i^e$ in finite-dimensional real space. For every edge $f=ij$ the pair condition of Lemma~\ref{lem:ucp} is precisely the last matrix inequality in \eqref{eq:SDP}. Its construction supplies a UCP map $\phi_f^e:A_f\to B(H_e)$ sending its pair of marks to $\Gamma(t_i^e),\Gamma(t_j^e)$ in a common finite Clifford carrier for this witness. The two images are fixed by the chosen witness, so all these edge maps agree on every interface (which is just the span of the unit and its symmetry). A vertex with no edges is sent to its own contraction in that carrier by the UCP map on $\C^2$ determined by $(I\pm\Gamma(t_i^e))/2$. At the selected edge $e$ the two-by-two difference vanishes, by the unit diagonal constraints, and hence $\phi_e^e$ is faithful multiplicative. Combine the finitely many witnesses by Hilbert direct sum. For each edge $f$ the resulting map on $S_f$ is UCP and has a faithful $*$-representation in component $f$. In every matrix size, if the total image is positive so is that component, which by faithfulness reflects the original matrix positivity. Thus each combined map is a unital complete-order embedding. Every non-isolated vertex is a complete-order subsystem of at least one such edge and is also reflected. For each isolated vertex append an additional carrier of dimension two, with its own full faithful marked symmetry, while sending all other vertices to zero symmetries by the trace maps on their edge charts. These compatible witnesses ensure faithful complete-order reflection also on isolated vertex algebras. The operator system spanned by all the common images is the required object.
\end{proof}
These are actual all-matrix-level conditions, not projections of a fixed finite truncation of matrix tests. The proof invokes Arveson and the standard Schwarz inequality for UCP maps (see Choi \cite{choimd}); the explicit dephasing sufficiency is constructive. For algebraic input numbers $g_{ij}$, both graph feasibility tests \textbf{C} and \textbf{S} are decidable by finite real-algebraic quantifier elimination applied to the principal-minor inequalities. Floating-point SDP feasibility and effective analysis of arbitrary unencoded real parameters are not assumed.

\subsection{Tree recovery, a one-loop theorem, and common certificates}
\begin{lemma}[Forest completion]\label{lem:forest}
A real partial symmetric matrix specified on the diagonal and the edges of a forest has a positive semidefinite completion if the diagonal is nonnegative and every specified two-by-two edge block is positive semidefinite.
\end{lemma}
\begin{proof}
Root each component. Select mutually orthogonal fresh directions for the roots with the specified lengths (a zero length means the zero vector). If a parent vector has squared norm $d>0$, its child with target squared length $d'$ and specified dot product $c$ is
\[
 (c/d)u+\sqrt{d'-c^2/d}\,w,
\]
where $w$ is a fresh unit direction orthogonal to all existing vectors. The pair determinant condition ensures a real root. For a zero parent the pair condition forces $c=0$; choose a fresh child of the specified length. Each vertex receives only one earlier neighbor constraint. The resulting vectors have exactly the required Gram entries, including all zero-diagonal cases.
\end{proof}
In particular a forest with our strict $|g_{ij}|<1$ always permits a positive \emph{definite} completion: each root and every child has a positive fresh component, so the list is linearly independent. Thus all three feasibility models exist on a tree. This recovers the tree case by a fully explicit finite carrier rather than selecting abstract compatible representations.

\begin{theorem}[One-cycle equivalence]\label{thm:cycle}
If $G$ has an edge $e=uv$ whose endpoints meet all cycles (deleting both vertices leaves a forest), then \textbf{S} and \textbf{C} are equivalent. In particular they agree for every connected unicyclic graph, and for every simple graph with at most four vertices.
\end{theorem}
\begin{proof}
\textbf{C} implies \textbf{S} by restriction. If \textbf{S} holds, take the selected edge matrix $R^e$ from Theorem~\ref{thm:S}. Consider the partial difference $K-R^e$ on the specified entries. It has nonnegative diagonal and positive two-by-two edge blocks by \eqref{eq:SDP}. Both endpoints have zero difference diagonal and thus every specified incident edge difference is zero. Complete the remaining forest by Lemma~\ref{lem:forest}, extend its Gram vectors by zero at $u,v$, and obtain a full positive semidefinite matrix $D$ completing the differences. Then $R^e+D$ is a full positive semidefinite completion of $K$, proving \textbf{C}. A unicyclic graph has such an edge on its cycle; removing the ends of any edge in a graph on at most four vertices leaves at most two vertices, hence a forest. Edgeless graphs have all tests trivially feasible. The proof also covers other graphs admitting the stated edge-deletion condition.
\end{proof}

There is an exact common type of certificate on the sharp level and these same one-loop diagrams.
\begin{theorem}[A finite negative Gram certificate]\label{thm:certificate}
If $K$ has no positive semidefinite completion, there exists a real positive semidefinite matrix $Y$ supported only on the specified diagonal and edge entries such that $\langle Y,K\rangle<0$. It yields a nonzero negative multiple of $I$ as a formally forced sum of squares in any alleged joint sharp representation. On the graphs of Theorem~\ref{thm:cycle}, the very same matrix obstructs complete-order gluing. The qualitative projection diagram is nevertheless realizable.
\end{theorem}
\begin{proof}
In the Euclidean space of real symmetric matrices let $\mathcal L$ be the affine space of completions and $\mathcal P$ the positive semidefinite cone. Their distance is positive: if it approached zero, positive semidefinite matrices approaching $\mathcal L$ would have diagonals tending to one, so all their entries would be bounded by Cauchy--Schwarz, giving a convergent subsequence into their intersection, contradiction. In fact their distance is attained since in any bounded-distance sequence of pairs the same diagonal argument bounds the positive semidefinite entries and hence both matrices. Choose nearest $P_0\in\mathcal P,L_0\in\mathcal L$ and set $Y=P_0-L_0$. First variation gives $\langle Y,P-P_0\rangle\ge0$ for $P\in\mathcal P$ and $\langle Y,L-L_0\rangle=0$ for $L\in\mathcal L$ (affine directions allow both signs). Taking $P=0,2P_0$ gives $\langle Y,P_0\rangle=0$, so $Y\succeq0$ by self-duality of the positive cone. Orthogonality to the unspecified affine directions is precisely the support condition. Finally
\[
 \langle Y,K\rangle=\langle Y,L_0\rangle
 =-\|Y\|_{\rm HS}^2<0 .
\]
Conversely such a certificate excludes all positive semidefinite completions by positivity of the trace pairing.

Decompose $Y=\sum_\ell w_\ell w_\ell^T$ into real columns. For alleged joint sharp symmetries $X_i$,
\[
 0\le\sum_\ell\Big(\sum_i(w_\ell)_i X_i\Big)^2
 =\sum_{ij}Y_{ij}(X_iX_j+X_jX_i)/2
 =\langle Y,K\rangle I<0 .
\]
The last equality uses the support restriction. If a complete-order model on a graph of Theorem~\ref{thm:cycle} existed, its witness $R^e$ and the positive difference completion $D$ would give $\langle Y,K\rangle=\langle Y,R^e+D\rangle\ge0$, again contradictory. The projection realization was constructed after Theorem~\ref{thm:C}.
\end{proof}
For the triangle with all three correlations $g=-3/4$, each pair chart is perfectly valid but $Y=\mathbf1\mathbf1^T$ gives $\langle Y,K\rangle=3+6g=-3/2$. A single common certificate thus excludes sharp and operator-system gluing, while the purely qualitative horizontal sum of three Boolean contexts is faithfully realizable. This is the first possible simple-cycle length. The latter model does not satisfy the discarded overlap equations, and is not advertised as retaining them.

\subsection{A sharp separation on five contexts}
For a complete graph $K_m$ with uniform edge value $g\in(-1,1)$, the full Gram matrix is $(1-g)I+g\mathbf1\mathbf1^T$. Its spectrum gives
\[
 \textbf{C}\quad\Longleftrightarrow\quad g\ge-1/(m-1)
 \qquad(m\ge2).
\]
\begin{theorem}[Uniform complete-graph threshold]\label{thm:threshold}
For $m\ge4$ the exact test \textbf{S} on this uniform family is $g\ge-1/3$. For $m=2,3$ the tests \textbf{S} and \textbf{C} agree. For general simple graphs of this binary chart class, five vertices is the minimum size at which \textbf{S} can hold and \textbf{C} fail.
\end{theorem}
\begin{proof}
For $m\ge4$, any common \textbf{S} embedding restricts to the $K_4$ subdiagram, where Theorem~\ref{thm:cycle} forces positive Gram and hence $g\ge-1/3$. To prove sufficiency, for a selected edge take unit vectors $a,b$ with $a\cdot b=g$. At every other vertex choose the same real vector
\[
 v=\frac{g}{1+g}(a+b),\qquad r=\|v\|^2=\frac{2g^2}{1+g}.
\]
It has dot product $g$ with both $a,b$. Its Gram witness is automatically positive semidefinite and gives unit diagonal at the selected endpoints. For an edge touching an endpoint the prescribed residual off-diagonal is zero; the remaining diagonal $1-r$ is nonnegative for the range $g\ge-1/3$, $|g|<1$. For an edge joining two other vertices, the residual two-by-two block has diagonals $1-r$ and off-diagonal $g-r$. Its positive semidefiniteness is $|g-r|\le 1-r$. If $g\ge0$, then $0\le r\le g<1$ and the inequality follows. If $-1/3\le g<0$, that inequality is $2r\le1+g$, equivalent to $(1-g)(1+3g)\ge0$. This proves every required witness in \eqref{eq:SDP}. Theorem~\ref{thm:S} proves \textbf{S}.

The small cases follow from Theorem~\ref{thm:cycle}. The same theorem rules out any graph with at most four vertices displaying \textbf{S} without \textbf{C}. With $m=5$ choose $g=-3/10$: it meets the \textbf{S} threshold but violates $g\ge-1/4$. In this witness $r=9/35$, all ten selected-edge witnesses can even use a qubit carrier because their vectors lie in a plane. Direct sum of ten edge qubits gives a dimension-20 common operator-system carrier, while the sharp sum-of-squares certificate $Y=\mathbf1\mathbf1^T$ forces $\big(\sum_i X_i\big)^2=-I$. This is impossible in any dimension.
\end{proof}
The proof is exact and does not depend on a numerical enumeration.

\subsection{Exact declared intersections and global marked order}
Local faithful gluing only requires agreement on a prescribed interface; it need not make that interface the \emph{entire} intersection. We now give a stronger exact criterion for the latter.

Treat the local pieces as vertex algebras and edge charts, with mark-index sets $U$ of size one or two. In a common faithful $C^*$-representation they have their generated algebras $A_U$. The declared pairwise intersection for pieces with sets $U,W$ is the common vertex algebra if they share a vertex, the smaller algebra if one is that contained vertex, and the scalar algebra if disjoint. Exactness refers to these algebraic intersections, not only to the named projections.

\begin{theorem}[Sharp declared pullbacks]\label{thm:intersection}
A common faithful sharp model with all these declared pairwise intersections exact exists if and only if $K$ has a positive semidefinite completion satisfying
\[
 \rank K^*_{U\cup W}=|U\cup W|
 \quad\text{for every pair of distinct local pieces } U,W .
\]
For a nested vertex-edge pair the rank requirement is already automatic from $|g|<1$.
\end{theorem}
\begin{proof}
Suppose the exact model exists. Its unital generated algebra is separable (finitely many generators); it has a faithful state $\omega$. Explicitly choose a countable dense list of positive norm-one elements and unit vector states evaluating each chosen positive element above $1/2$; a positive summable convex mixture of these is faithful by density. Then $K^*_{ij}=\operatorname{Re}\omega(X_i X_j)$ is a completion as before. If a principal union block is singular, faithfulness makes a nonzero real coefficient combination of the corresponding symmetries equal to zero: its square has state zero. Each edge pair is linearly independent, and each vertex symmetry is nonzero. For adjacent edges with common $i$, a rank deficiency makes $X_j$ a linear combination of $X_i,X_k$ for the two other endpoints (the coefficient on each other endpoint must be nonzero by edge independence). Hence the two edge algebras coincide, contradicting their exact common vertex algebra. For disjoint edges, a dependency expresses a nonzero combination of one pair as a nonzero combination of the other. It is nonscalar because a nonzero linear combination of the two independent local Pauli symmetries is traceless in that faithful $M_2$ chart. This gives an unwanted common nonscalar element. For disjoint vertex-edge or vertex-vertex pieces the same dependence gives a nonscalar vertex symmetry in the other chart. Nested pairs cannot be deficient by edge independence. Thus all required union blocks have full rank.

Conversely choose unit Gram vectors $n_i$ for the completion and use the even Clifford model of Lemma~\ref{lem:cliff}. Every vertex piece is the span of $I,\Gamma(n_i)$; every edge piece has linear span
\[
 I,\ \Gamma(n_i),\ \Gamma(n_j),\ \Gamma(n_i)\Gamma(n_j).
\]
This is its full $M_2$, by the matrix-unit argument. The last term equals the scalar $g_{ij}I$ plus a grade-two Clifford element corresponding linearly to $n_i\wedge n_j$. Grade-zero, grade-one, and grade-two spaces are linearly independent by monomial orthogonality, and the grade-two linear map from bivectors is injective (use the independent ordered generator products). If distinct edges share one vertex, full rank of their three vectors means their vector planes meet exactly on that vertex line, and their two bivectors are independent. If disjoint, full rank of their four vectors means their vector planes intersect in zero and their two bivectors are independent. Thus equality of an element of the two chart spans forces precisely the prescribed intersection on each of these grades. For vertex pieces the same grade-one argument gives the stated subset or scalar intersection. This proves exactness in the chosen model.
\end{proof}
Trees admit positive definite completions by the fresh-direction construction, so in that case all these intersections are exact. A useful distinction already occurs on one cycle: for the uniform triangle $g=-1/2$, the Gram matrix is positive semidefinite of rank two, so the three faithful edge representations do exist. But $\sum_i X_i=0$ is forced by the square identity and all three edge algebras coincide. The declared distinct $M_2$ intersections are impossible. This is a separate obstruction from the nonexistence of local faithful embeddings.

There is also a precise condition for order reflection of the \emph{whole marked horizontal sum} in a sharp model:
\begin{proposition}
Such reflection with the fixed pair-chart overlaps is possible iff there is a positive semidefinite completion with $|K^*_{ij}|<1$ for all distinct vertices, including nonedges.
\end{proposition}
\begin{proof}
An order-reflecting model cannot identify distinct marked rays or their complements. The faithful-state completion above therefore has strict values: if $K^*_{ij}=\pm1$, the square expectation of $X_i\mp X_j$ is zero, so the symmetries would coincide up to sign. Conversely in the even Clifford model, strict Gram values mean the corresponding symmetries are not equal up to sign (the grade-one map is injective). They have trace zero by Clifford monomial orthogonality, so every marked projection has half the common finite rank. Distinct such projections cannot be comparable; all intended complements and only intended nontrivial comparisons occur. This is exactly the whole horizontal-sum order. It is not necessary to require all the larger chart-algebra intersections from Theorem~\ref{thm:intersection} for this order condition.
\end{proof}

\subsection{Actual colimits and comparison maps}
We specify the morphisms to avoid conflating forgetting with preserving sharpness.

For the $C^*$ diagram with all unital $*$-homomorphisms, take the universal unital algebra on selfadjoint symmetries $X_i$ with $X_iX_j+X_jX_i=2g_{ij}I$ on edges. It is obtained from the full unital free product of the vertex algebras by quotienting the closed ideal of these relations; existence of the free product is the usual unital $C^*$ construction by the universal representation norm. Any compatible chart maps on the vertices satisfy the relations, and conversely any solution supplies the chart maps by the matrix-unit proof. Thus this quotient is exactly the diagram colimit (allowing the zero algebra in the inconsistent case). If the completion test fails there is no nonzero cocone; if it holds each edge map into the colimit is faithful by the explicit representation. For commuting square diagrams of actual embeddings into a fixed algebra, the intersection of their image subalgebras is the pullback in the unital $*$-homomorphism category: every compatible preimage factors uniquely through this intersection. Theorem~\ref{thm:intersection} characterizes when these pullbacks are exactly the prescribed shared pieces in a faithful model, rather than enlarged intersections.

For operator systems take all UCP maps. We give a direct concrete colimit construction for this family. Consider the set of all finite-dimensional compatible tuples of UCP local chart-system maps, i.e., all selfadjoint contraction tuples $(T_i)$ on each standard finite-dimensional complex carrier whose pairs give UCP maps of $S_{ij}$. These tuples exist, e.g., all-zero symmetry images from the scalar trace maps. Take the Hilbert direct sum over this set, and the operator system
\[
 \mathcal U=\operatorname{span}_{\C}\{I,\bigoplus T_i:i\in V\}.
\]
The local maps into $\mathcal U$ are UCP. Any tuple on an arbitrary common Hilbert space induces a UCP map out of $\mathcal U$: if a matrix of formal linear combinations is not positive in the target, a finite vector witness in $H^k$ compresses the entire tuple to a finite-dimensional compatible tuple retaining that nonpositivity; every linear equality is likewise tested by finite-dimensional compressions (use both input and output vectors for matrix coefficient tests). Thus all defining equalities descend and all matrix positive cones are preserved when mapping $\mathcal U$ into the target. The target can be restricted to its given operator subsystem since the map's range is its specified linear span. Uniqueness follows from the generators. This is the universal colimit, not merely an existence of faithful local embedding. Exactly when Theorem~\ref{thm:S} holds its local maps are complete-order embeddings.

The formal generators $I,T_i$ in this colimit are linearly independent: independently assign sufficiently small real scalar values to all $T_i$. For each edge the two original unit axes are independent, so any sufficiently small pair of values is realized as the two expectations of a Bloch-density state on $M_2$ (solve the two independent linear equations for a sufficiently short Bloch vector). Finitely many edges permit one common positive bound on all scalar assignments. Thus a complex linear form in the unit and these labels vanishing on all compatible scalar tuples must have every coefficient zero. Consequently whenever the local maps are UCO, their intersections in $\mathcal U$ are exactly the spans of the common labels, which are the prescribed operator-system interfaces (or just the common unit). These intersections are actual pullbacks of the embedded operator systems, since compatible UCP maps into the two subsystems factor uniquely through their intersection, with its inherited matrix order. Moreover a finite-carrier faithful solution from Theorem~\ref{thm:S} can have exact such intersections by appending a finite set of the above scalar tuples spanning all coordinate linear tests, preserving local reflection and making the global label span independent. Exact intersection here is a statement about linear systems and shared unit/symmetry labels, not about the $C^*$-algebras they generate.

For projection logic take morphisms preserving bounds, complement and all defined orthosums, with order-reflecting maps as the faithful subclass. A compatible weak cocone from the binary diagram is just a consistent assignment to each vertex Boolean pair. The horizontal sum of those pairs is the colimit for these weak morphisms: every nontrivial orthosum or complement relation of the horizontal sum is within a block. Its maps are order reflecting locally, and its embedded images intersect in precisely the shared Boolean block or the common bounds as declared. Intersections of weak sublogics in one physical projection model are themselves weak sublogics and give pullbacks for their embeddings. We do not claim the universal colimit property in an embeddings-only category (other compatible cocones may identify nonadjacent labels).

There are typed comparisons between these diagram theories. Unital $*$-homomorphisms induce UCP maps, and faithful ones are unital complete-order embeddings, so forgetting multiplication is functorial. A unital UCP map between concrete operator systems is a weak projection morphism on chosen physical weak sublogics if it maps every projection in the chosen source weak sublogic into the designated target weak sublogic: orthogonal sums are preserved by linearity and projection preservation (a sum of two projections that is again a projection is orthogonal), and complement by unitality. If it is UCO, inherited order of projections is also reflected. This gives a well-defined projection comparison functor in the category with these marked projection-preserving arrows; the images of the weak logic are in the source operator system because it is closed under linear combinations. There is \emph{no} such projection-preserving forgetful map for arbitrary UCO arrows with their actual projection marks: the map $(a,b)\mapsto\operatorname{diag}(a,b,(a+b)/2)$ from $\C^2$ to $M_3$ is a unital complete-order embedding (the first two coordinates give a UCP inverse), but a marked nontrivial projection is sent to an effect with eigenvalue $1/2$.

For our edge charts, a UCO cocone with all marked outcome images projections extends to a sharp cocone: extend each local UCP map from $S_{ij}$ to $M_2$ by Arveson; the two marked symmetry images are unitary, so their preimages belong to the multiplicative domain, by equality in the Schwarz inequality for each symmetry and its adjoint (Choi \cite{choimd}). Since the symmetries generate $M_2$, that extension is multiplicative and faithful. Thus the sharp-marked category has exactly the \textbf{C} feasibility criterion, unlike the unrestricted \textbf{S} category. When the $C^*$ colimit is nonzero the universal system maps UCP to it by the shared generators. When it is zero (the negative triangle), the qualitative projection colimit is still nonzero; the comparisons neither reflect existence universally nor preserve the shared quantitative data when forgetting it. The K5 example further separates the unconditional complete-order and sharp tests. In the embeddings-only categories we assert these feasibility and intersection statements, not nonexistent universal amalgams for arbitrary diagrams.

\section{Open problems and the hierarchy of research priorities}
\subsection{What is already settled}
The distinctions in Table~\ref{status-table} organize the remaining work. One should not relabel a solved local existence result as an unresolved general extension problem, nor claim that a counterexample to one data language resolves every embedding question. Two binary sharp labels are now explicitly classified in the scalar-order setting, with the published subhomogeneous classification credited. Exact tree gluing has already been established by operator-system pushout/extension methods; its quantitative carrier problem remains. The example on five binary vertex contexts is a whole-family comparison theorem and does not settle arbitrary diagrams. 
\begin{table}[ht]
\centering\small
\begin{tabular}{p{.29\textwidth}p{.35\textwidth}p{.25\textwidth}}
\toprule
Problem/data & Established boundary & Remaining task\\\midrule
Scalar vs matrix order & transpose; two-mark scalar visibility and level 2 & general 3-mark uniform level refuted; finite carrier incidence restricted\\
Local system gluing & tree amalgam, edge exact intersection bounds & sharp optimal dimension, prescribed cross tests\\
Sharp extension & counterexample; fixed algebraic matrices decidable & finitely presented infinite source with specified constraints\\
Sequential tomography & faithful norm profile; no uniform horizon & optimal finite nonuniform data\\
Binary graph comparison & Pauli edge SDP and sharp Gram completion & general matrix-system interfaces\\
Lifting and exactness & SW negative, positive matrix-range subclasses & characterize special reconstructible subclasses\\\bottomrule
\end{tabular}
\caption{Known, scope-limited and unresolved parts of the programme.}\label{status-table}
\end{table}
\subsection{Three sharp generators: a uniform finite-level obstruction}
For a fixed pair of finite matrix carriers, positivity at sufficiently many levels controls complete positivity. The situation changes if carrier sizes and irreducible dimensions are unrestricted. The following construction gives an elementary unbounded-level obstruction within systems generated by actual projections; it is not a claim of priority for polynomial identities or universal operator systems.
\begin{proposition}
For every positive integer $k$ there exist two operator systems, both spanned by the unit and three marked projections, whose label-preserving linear identification preserves the matrix-positive cones in both directions for all levels $\ell\le k$, but is not a complete-order isomorphism.
\end{proposition}
\begin{proof}
Let $A=C^*(\mathbb Z_2*\mathbb Z_2*\mathbb Z_2)$ and write $x_1,x_2,x_3$ for its universal self-adjoint unitaries. Put $U=\operatorname{span}\{1,x_1,x_2,x_3\}$, equivalently the span of the unit and $p_i=(1+x_i)/2$. Let $q_k:A\to A_k$ be the homomorphism into the product of all unital representations on complex spaces of dimensions at most $2k$, with $A_k=q_k(A)$ and $U_k=q_k(U)$. The scalar characters given by the eight assignments $x_i=\pm1$ establish linear independence of the four marked coordinates in both systems. The map $q_k$ preserves all positive cones.

For the converse at level $\ell\le k$, let $F\in M_\ell(U)_{\rm sa}$ be nonpositive in $M_\ell(A)$. In a faithful representation of $A$, take a negative quadratic-form witness $\xi=(\xi_1,\ldots,\xi_\ell)$. On the nonzero span $W$ of the components, the compressions $T_i=P_Wx_i|_W$ are self-adjoint contractions. The three independent Halmos dilations on the same $W\oplus W$,
\[
X_i=\begin{pmatrix}T_i&(I-T_i^2)^{1/2}\\(I-T_i^2)^{1/2}&-T_i\end{pmatrix},
\]
are self-adjoint unitaries. They give a representation of $A$ of dimension at most $2\ell\le2k$. Evaluate $F$ in it on the original witness in the first copy of $W$: the quadratic form is unchanged because $F$ is linear in the generators. Thus the image of $F$ is nonpositive in at least one coordinate of $A_k$. Self-adjointness is also reflected by the linear isomorphism on $U$. This proves equality of the cones in the stated levels.

The product defining $A_k$ satisfies the standard polynomial identity $s_{4k}=0$, by the Amitsur--Levitzki theorem \cite{AL}; so does its subalgebra $A_k$. In contrast $A$ surjects onto $M_{2m}$ for every $m\ge1$. To see this, decompose $\C^{2m}=\bigoplus_{j=1}^m\C^2$ and choose two rank-one projections in each summand at distinct angles in $(0,\pi/2)$. Their block-diagonal sums generate $\bigoplus_{j=1}^mM_2$: within each block the pair is noncommuting, and the compression $pqp$ has distinct nonzero eigenvalues on the $m$ first lines, separating those lines by polynomials and hence separating the full blocks using the second projection. Their joint commutant consists of scalars on each block. A third rank-one projection onto a vector with nonzero component in every block forces an element of that commutant commuting with the third projection to have the same scalar on every block. The three projections therefore generate $M_{2m}$, and corresponding symmetries define a quotient of $A$. For $m>k$, the minimum degree assertion in Amitsur--Levitzki shows that $s_{4k}$ is not an identity in that quotient. Hence $A$ does not satisfy $s_{4k}=0$.

If the marked linear identification $U\to U_k$ were a complete-order isomorphism, the sharp-generator extension argument would make it a marked *-isomorphism between the generated algebras, which contradicts the polynomial-identity distinction. The asserted obstruction follows.
\end{proof}
\begin{question}[Finite ambient and additional incidence constraints]
What sharper level bounds hold when both carrier algebras are finite dimensional, or when the three or more projections satisfy specified additional incidence/product relations? The above uniform finite-level statement with arbitrary carriers has a negative answer. It does not resolve the least bound for two finite matrix carriers with given sizes, nor the constraints that force lower-dimensional irreducible representations. The two-mark case is settled by level two, and any general fixed-carrier estimate must respect the previously stated dimension bounds.
\end{question}
\begin{question}[Optimal faithful common carrier]
Given a tree of concrete systems with complete-order edge identifications, find sharp minimal matrix dimensions with exact adjacent intersections and with a prescribed set of cross-vertex linear tests. Starting upper bounds arise from the direct-sum and scalar-annihilator witnesses. Lower bounds must use representations of locally sharp generating matrix factors or other order-theoretic invariants. The trivial local existence question is no longer open. Product relations are a typed stronger problem and should use a faithful *-representation, not an arbitrary UCP witness.
\end{question}
\subsection{Finite-carrier compression preserving designated sharp images}
\begin{proposition}
Let $A$ be a finite-dimensional unital C*-algebra, $P\subset A$ a finite set of projections and $\Phi:A\to B(H)$ a UCP map carrying every $p\in P$ to a projection. Suppose a finite list of linear relations between image labels, self-adjoint matrix positivity and nonpositivity tests, and distinctness tests on image labels is to be retained. Then these requirements hold for a UCP map into a finite matrix algebra, still taking all designated images to projections. If $m$ is the total number of vector components of chosen negative and distinctness witnesses (with at least one added unit vector if there are none), the matrix dimension is at most $m\,\dim_\C C^*(P,1)$. For $A=M_n$ it is at most $mn^2$.
\end{proposition}
\begin{proof}
Each marked projection belongs to the multiplicative domain of $\Phi$, by the equality in both Schwarz inequalities for $p=p^*=p^2$ and $\Phi(p)$ sharp. Hence the unital algebra $A_0=C^*(P,1)$ is contained in that domain and $\Phi|_{A_0}$ is a representation. Choose the finitely many vector components of negative witnesses, and for every distinctness requirement choose vectors witnessing a nonzero coefficient of the difference; let their set be $\Xi$. Define $W=\operatorname{span}\{\Phi(a)\xi:a\in A_0,\ \xi\in\Xi\}$. It contains $\Xi$, has dimension at most $|\Xi|\dim A_0$, and is invariant under $\Phi(A_0)$, hence reducing since this is a *-algebra. Compression to $W$ gives a UCP map and still a representation on $A_0$; all marked projections stay sharp. Linear relations and all positive tests pass under compression. Negative matrix quadratic forms and nonzero coefficients are unchanged on the witnesses, so all their tests remain valid. A non-self-adjointness test can likewise be witnessed by a nonzero coefficient of the difference with its adjoint. The bound follows.
\end{proof}
The statement concerns internal homogeneous or inhomogeneous linear relations among images and unit, not arbitrary externally fixed matrices on an ambient carrier. At fixed finite source and finite target, the Choi matrix gives a semialgebraic feasibility test for rational/algebraic data. For the finite test class above, the dimension bound eliminates the unrestricted finite-carrier existence question. In particular if all that is required is that sharp designated inputs be mapped to sharp outputs, the identity is a witness; additional genuine constraints must be specified.
\begin{proposition}[General infinite-presentation obstruction]
There is a nonzero finitely presented unital C*-algebra with five designated projections and rational relations admitting no finite-dimensional unital completely positive map that sends all five projection marks to projections.
\end{proposition}
\begin{proof}
Let $A$ be the universal unital C*-algebra generated by projections $p_1,\ldots,p_5$ with $S=\sum_i p_i$, $[S,p_i]=0$ and $2S^2-10S+11I=0$. The universal norm exists because projections are contractions and there is a nonzero model: Ozawa's Theorem A.1 in \cite{MRozawa} gives five projections in the hyperfinite $II_1$ factor summing to $((5-\sqrt3)/2)I$. This scalar is in the interior of the sums-of-five-projections interval. If a unital CP map to a nonzero matrix algebra sends each mark to a projection, each mark belongs to its multiplicative domain, so the map restricts to a unital *-representation on $A$, which is generated by the marks. In the image every eigenspace of the sum reduces all five projections. Its normalized matrix trace expresses the corresponding root $(5\pm\sqrt3)/2$ as the sum of five integer ranks divided by its dimension. The irrationality contradiction excludes such a map. This follows from the known sum-of-projections obstruction and the multiplicative-domain theorem, without a novelty claim.
\end{proof}
\begin{question}[Sharp extension from an infinite presented source]
The unrestricted finite-witness claim for finitely presented sources is refuted by the preceding proposition. Which explicitly restricted classes of finitely presented unital C*-algebras and marked subsystems ensure finite witnesses, and what effective bounds hold for selected internal image relations, matrix-order tests and sharpness constraints? This question concerns infinite-dimensional source algebras or extra genuinely nonlinear requirements (e.g. specified additional product relations or rank-history data), not the solved finite-source compression test. A finite presentation must be typed so that numerical feasibility in fixed dimensions encodes the actual universal relations rather than an unrelated arbitrary map from a finite vector space. Slofstra \cite{Slofstra} (Theorems 1.2--1.3 and Corollary 1.4) establishes undecidability of perfect strategies in the relevant general linear-system-game models and arbitrarily large decision complexity in a restricted finite-dimensional family. The representation-theoretic reduction uses the distinguished central involution in the presented solution group (Theorems 3.2--3.3). These are prior barriers for sufficiently general presentation languages, not an immediate reduction for arbitrary finite lists of our UCP tests; only explicitly restricted classes are candidates for a positive theorem.
\end{question}
\begin{question}[Finite coherent data under faithful reference]
For a known finite-dimensional generated C*-algebra, improve the $2D$ degree bound for flat word-Gram certificates by exploiting word-generation length, prescribed measurement structure and faithful observation. Quantify robustness under noise with a lower bound on the nonzero Gram eigenvalues; do not infer exact rank from approximate moment matching alone. The universal bound depending only on dimension of the linear span is already refuted. The issue is an identifiable model or constrained family, not unrestricted reconstruction from finitely many experiments.
\end{question}
\begin{question}[General interface diagrams]
Extend the binary Pauli graph comparison to fixed higher-dimensional charts whose interfaces are arbitrary finite-dimensional operator systems and finite-dimensional algebras. Determine when full matrix-order compatibility over cycles promotes to a common faithful representation, and when additional cross-order tests or intersection conditions obstruct it. The edge-witness proof uses a two-dimensional real contraction and a dephasing realization; this is the first step that must be replaced in a more general theorem. A uniform Gram completion is not justified when local products and interfaces are no longer encoded by scalar anticommutators.
\end{question}
\begin{question}[Matrix range geometry and lifting]
Distinguish two problems: for a fixed UCP map $\phi:S\to Q(H)=B(H)/K(H)$, does there exist a UCP map $\widetilde\phi:S\to B(H)$ with $q\widetilde\phi=\phi$? For a fixed tuple $T$ of operators, does there exist a tuple of compact perturbations $K$ with $\mathcal W(T+K)=\mathcal W(q(T))$ at every matrix level? The latter is a prescribed-tuple Smith--Ward geometry problem, not merely a lifting property of an abstract operator system. Identify explicit classes of sharp-generator systems with one or both properties, checking hypotheses and the distinction in the proofs. General Smith--Ward and hyperrigidity conjectures have negative counterexamples; the appropriate target is a class-specific characterization, not resuscitation of the false universal statement. Pursue concrete CP-extension and boundary conditions, and compare finite-level approximations and faithful generated-envelope data.
\end{question}
\section{Conclusion}
Operator systems are not simply weakened C*-algebras. Their complete order provides an independent category, a robust representation theorem, a canonical C*-envelope and an operational language of quantum state and channel tests. The strongest reconstruction results demand all matrix levels or additional explicitly defined coherent witnesses; the weakest projection diagram may intentionally discard overlap information. Exact graph criteria in the binary Pauli family show concretely how to track the information lost at each level. Open questions should be pursued at the weakest stated hypotheses consistent with the desired conclusion, while retaining the typed distinction between algebraic, metric, matrix-order, and operational data. A general equality theory or arbitrary orthomodular embedding classification is not inferred.


\begin{thebibliography}{999}\bibitem{r1} A. S. Kavruk, V. I. Paulsen, I. G. Todorov, M. Tomforde, Tensor products of operator systems (2009), \url{https://arxiv.org/pdf/0910.2210}.
\bibitem{r2} A. S. Kavruk, V. I. Paulsen, I. G. Todorov, M. Tomforde, Quotients, exactness, and nuclearity in the operator system category (2010), \url{https://arxiv.org/pdf/1008.2811}.
\bibitem{r3} A. S. Kavruk, Nuclearity related properties in operator systems (2011), \url{https://arxiv.org/pdf/1107.2133}.
\bibitem{r4} B. Passer, V. I. Paulsen, Matrix range characterizations of operator system properties (2019), \url{https://arxiv.org/pdf/1912.06279}.
\bibitem{r5} K. R. Davidson, M. Kennedy, The Choquet boundary of an operator system (2013), \url{https://arxiv.org/pdf/1303.3252}.
\bibitem{r6} B. Passer, O. M. Shalit, B. Solel, Minimal and maximal matrix convex sets (2017), \url{https://arxiv.org/pdf/1706.05654}.
\bibitem{r7} D. Kerr, H. Li, On Gromov--Hausdorff convergence for operator metric spaces (2004), \url{https://arxiv.org/pdf/math/0411157}.
\bibitem{r8} S. J. Harris, S.-J. Kim, Crossed products of operator systems (2018), \url{https://arxiv.org/pdf/1803.10759}.
\bibitem{r9} R. Clou\^{a}tre, M. Hartz, Multiplier algebras of complete Nevanlinna-Pick spaces: dilations, boundary representations and hyperrigidity (2016), \url{https://arxiv.org/pdf/1612.03936}.
\bibitem{r10} B. Musto, D. Reutter, D. Verdon, A compositional approach to quantum functions (2017), \url{https://arxiv.org/pdf/1711.07945}.
\bibitem{r11} M. Scherer, A Three-Dimensional Operator System without the Smith--Ward Property (2026 v2 July 13), \url{https://arxiv.org/pdf/2607.04274v2}.
\bibitem{r12} S. J. Harris, Ubiquity of counterexamples to the Smith-Ward problem (2026), \url{https://arxiv.org/pdf/2607.11001}.
\bibitem{r13} B. Bilich, M. Scherer, Commutative Counterexamples to Arveson's Hyperrigidity Conjecture (Oct2026), \url{https://arxiv.org/pdf/2610.26556v1}.
\bibitem{r14} D. P. Blecher, B. Magajna, Dual operator systems (2008), \url{https://arxiv.org/pdf/0807.4250}.
\bibitem{r15} D. Farenick, A. S. Kavruk, V. I. Paulsen, I. G. Todorov, Operator systems from discrete groups (2012), \url{https://arxiv.org/pdf/1209.1152}.
\bibitem{r16} V. I. Paulsen, I. G. Todorov, Quantum chromatic numbers via operator systems (2013), \url{https://arxiv.org/pdf/1311.6850}.
\bibitem{r17} V. Gupta, P. Luthra, Operator system nuclearity via C*-envelopes (2014), \url{https://arxiv.org/pdf/1408.4312}.
\bibitem{r18} S. J. Harris, V. I. Paulsen, Unitary correlation sets (2016), \url{https://arxiv.org/pdf/1612.02791}.
\bibitem{r19} T. B. Russell, Characterizations of ordered operator spaces (2016), \url{https://arxiv.org/pdf/1608.00939v3}.
\bibitem{r20} V. I. Yashin, The extension of semigroups on operator systems (2022), \url{https://arxiv.org/pdf/2206.09270}.
\bibitem{r21} M. Anoussis, A. Chatzinikolaou, I. G. Todorov, Operator systems, contextuality and non-locality (2024), \url{https://arxiv.org/pdf/2405.11152}.
\bibitem{r22} S. Atkinson, Graph products of completely positive maps (2017), \url{https://arxiv.org/pdf/1706.07389}.
\bibitem{r23} W. Winter, J. Zacharias, Completely positive maps of order zero (2009), \url{https://arxiv.org/pdf/0903.3290}.
\bibitem{r24} I. Goldbring, T. Sinclair, On the axiomatizability of C*-algebras as operator systems (2016), \url{https://arxiv.org/pdf/1603.05444}.
\bibitem{r25} I. Goldbring, T. Sinclair, Omitting types in operator systems (2015 v5), \url{https://arxiv.org/pdf/1501.06395}.
\bibitem{r26} B. Xhabli, The super operator system structures and their applications in quantum entanglement theory (2011), \url{https://arxiv.org/pdf/1107.2366}.
\bibitem{r27} I. G. Todorov, L. Turowska, Quantum no-signalling correlations and non-local games (2020), \url{https://arxiv.org/pdf/2009.07016}.
\bibitem{r28} P. Pietrzycki, J. Stochel, Hyperrigidity I: singly generated commutative C*-algebras (2024 revised), \url{https://arxiv.org/pdf/2405.20814}.
\bibitem{r29} B. Bilich, A. Dor-On, Arveson's hyperrigidity conjecture is false (2024), \url{https://arxiv.org/pdf/2404.05018}.
\bibitem{r30} M. Scherer, A finite dimensional counterexample for Arveson's hyperrigidity conjecture (2025), \url{https://arxiv.org/pdf/2502.10286}.
\bibitem{r31} R. Clou\^{a}tre, I. Thompson, Rigidity of operator systems: tight extensions and noncommutative measurable structures (2024), \url{https://arxiv.org/pdf/2406.16806}.
\bibitem{r32} K. R. Davidson, M. Kennedy, Choquet order and hyperrigidity for function systems (2016 version), \url{https://arxiv.org/pdf/1608.02334}.
\bibitem{r33} R. Araiza, T. Russell, An abstract characterization for projections in operator systems (2020), \url{https://arxiv.org/pdf/2006.03094}.
\bibitem{r34} R. Araiza, T. Russell, Operator Systems Generated by Projections (2023), \url{https://arxiv.org/pdf/2302.12951}.
\bibitem{r35} E. Evert, J. W. Helton, I. Klep, S. McCullough, Extreme points of matrix convex sets, free spectrahedra and dilation theory (2019 v2), \url{https://arxiv.org/pdf/1612.00025v2}.
\bibitem{r36} I. Klep, S. McCullough, T. \v{S}trekelj, Duality, extreme points and hulls for noncommutative partial convexity (2024), \url{https://arxiv.org/pdf/2412.13267}.
\bibitem{r37} L. Mawhinney, I. G. Todorov, Inductive limits in the operator system and related categories (2017), \url{https://arxiv.org/pdf/1705.04663}.
\bibitem{r38} K. H. Han, V. I. Paulsen, An approximation theorem for nuclear operator systems (2010), \url{https://arxiv.org/pdf/1009.2541}.
\bibitem{r39} D. Farenick, V. I. Paulsen, Operator system quotients of matrix algebras and their tensor products (2011), \url{https://arxiv.org/pdf/1101.0790}.
\bibitem{r40} D. Farenick, A. S. Kavruk, V. I. Paulsen, I. G. Todorov, Characterisations of the weak expectation property (2013), \url{https://arxiv.org/pdf/1307.1055}.
\bibitem{r41} K. R. Davidson, M. Kennedy, Noncommutative Choquet theory (2019), \url{https://arxiv.org/pdf/1905.08436}.
\bibitem{r42} M. Kennedy, S.-J. Kim, N. Manor, Nonunital operator systems and noncommutative convexity (2021), \url{https://arxiv.org/pdf/2101.02622}.
\bibitem{r43} M. Lupini, Operator space and operator system analogs of Kirchberg's nuclear embedding theorem (2015), \url{https://arxiv.org/pdf/1502.05966}.
\bibitem{r44} B. Passer, Shape, scale, and minimality of matrix ranges (2018), \url{https://arxiv.org/pdf/1803.09212}.
\bibitem{r45} D. Barto\v{s}ov\'{a}, J. L\'{o}pez-Abad, M. Lupini, B. Mbombo, The Ramsey property for Operator spaces and noncommutative Choquet simplices (2020), \url{https://arxiv.org/pdf/2006.04799}.
\bibitem{r46} D. P. Blecher, T. B. Russell, Real operator systems (2025), \url{https://arxiv.org/pdf/2502.12126}.
\bibitem{r47} T. B. Russell, Characterizations of ordered self-adjoint operator spaces (2015), \url{https://arxiv.org/pdf/1508.06272}.
\bibitem{r48} V. I. Paulsen, I. G. Todorov, M. Tomforde, Operator system structures on ordered spaces (2009 v2), \url{https://arxiv.org/pdf/0904.3783v2}.
\bibitem{r49} N. Johnston, E. St\o{}rmer, Mapping cones are operator systems (2011 v2), \url{https://arxiv.org/pdf/1102.2012v2}.
\bibitem{r50} D. P. Blecher, C. H. Pretorius, Real decomposable maps on operator systems (2025), \url{https://arxiv.org/pdf/2509.17708}.
\bibitem{r51} S. J. Harris, Four-dimensional operator systems without the lifting property (2025), \url{https://arxiv.org/pdf/2508.00113}.
\bibitem{r52} K. H. Han, A Kirchberg type tensor theorem for operator systems (2016 v5), \url{https://arxiv.org/pdf/1409.1306v5}.
\bibitem{r53} E. Evert, B. Passer, Matrix convex sets over the Euclidean ball and polar duals of real free spectrahedra (2025), \url{https://arxiv.org/pdf/2507.20325}.
\bibitem{r54} G. Boreland, I. G. Todorov, A. Winter, Sandwich theorems and capacity bounds for non-commutative graphs (2019), \url{https://arxiv.org/pdf/1907.11504}.
\bibitem{r55} M. Argerami, D. Farenick, C*-envelopes of Jordan operator systems (2013), \url{https://arxiv.org/pdf/1308.3630}.
\bibitem{r56} M. Argerami, D. Farenick, The noncommutative Choquet boundary of periodic weighted shifts (2012), \url{https://arxiv.org/pdf/1207.1300}.
\bibitem{r57} P. Luthra, A. Kumar, Embeddings and C*-envelopes of exact operator systems (2021 version), \url{https://arxiv.org/pdf/1603.01491}.
\bibitem{r58} M. Argerami, S. Coskey, M. Kalantar, M. Kennedy, M. Lupini, M. Sabok, The classification problem for finitely generated operator systems and spaces (2015), \url{https://arxiv.org/pdf/1411.0512v3}.
\bibitem{r59} C. M. Ortiz, V. I. Paulsen, Quantum graph homomorphisms via operator systems (2015), \url{https://arxiv.org/pdf/1505.00483}.
\bibitem{r60} A. Dor-On, T. Russell, On C*-nuclearity of graph operator systems (2026), \url{https://arxiv.org/pdf/2610.01676}.
\bibitem{r61} C. M. Ortiz, V. I. Paulsen, Lov\'{a}sz theta type norms and Operator Systems (2014), \url{https://arxiv.org/pdf/1412.7101}.
\bibitem{r62} A. Connes, W. D. van Suijlekom, Spectral truncations in noncommutative geometry and operator systems (2020), \url{https://arxiv.org/pdf/2004.14115}.
\bibitem{r63} M. Verhoeven, Spectral truncations of SU(2) and the spectral localizer (2026), \url{https://arxiv.org/pdf/2610.19791}.
\bibitem{r64} M. Argerami, The matricial range of E21 (2017), \url{https://arxiv.org/pdf/1710.08622}.
\bibitem{r65} A. Bluhm, I. Nechita, Joint measurability of quantum effects and the matrix diamond (2018), \url{https://arxiv.org/pdf/1807.01508}.
\bibitem{r66} A. Bluhm, I. Nechita, Compatibility of quantum measurements and inclusion constants for the matrix jewel (2018), \url{https://arxiv.org/pdf/1809.04514}.
\bibitem{r67} D. Farenick, The operator system of Toeplitz matrices (2021), \url{https://arxiv.org/pdf/2103.16546}.
\bibitem{r68} D. Farenick, Categorical relations and bipartite entanglement in tensor cones for Toeplitz and Fej\'{e}r--Riesz operator systems (2023), \url{https://arxiv.org/pdf/2312.01462}.
\bibitem{r69} D. Farenick, M. McBurney, Toeplitz separability, entanglement, and complete positivity using operator system duality (2023 v2), \url{https://arxiv.org/pdf/2208.03236v2}.
\bibitem{r70} D. Farenick, C.-K. Li, S. Singla, Geometry of essential matrix ranges and the Smith--Ward problem for operator systems (current PDF of 2510.08322, title changed), \url{https://arxiv.org/pdf/2510.08322}.
\bibitem{r71} C. Kleski, Boundary representations and pure completely positive maps (2011), \url{https://arxiv.org/pdf/1110.4149}.
\bibitem{r72} A. Zalar, Operator Positivstellens\"{a}tze for noncommutative polynomials positive on matrix convex sets (2016), \url{https://arxiv.org/pdf/1602.00765}.
\bibitem{r73} M. Kennedy, E. Shamovich, Noncommutative Choquet simplices (2019), \url{https://arxiv.org/pdf/1911.01023}.
\bibitem{r74} K. R. Davidson, A. Dor-On, O. M. Shalit, B. Solel, Dilations, inclusions of matrix convex sets, and completely positive maps (2016), \url{https://arxiv.org/pdf/1601.07993}.
\bibitem{r75} K. R. Davidson, B. Passer, Strongly peaking representations and compressions of operator systems (2020), \url{https://arxiv.org/pdf/2005.11582}.
\bibitem{r76} D. Farenick, F. Huntinghawk, A. Masanika, S. Plosker, Complete order equivalence of spin unitaries (2021), \url{https://arxiv.org/pdf/2006.06810}.
\bibitem{r77} D. Farenick, O. R. Ojo, S. Plosker, Universality of Weyl unitaries (2022), \url{https://arxiv.org/pdf/2101.00129}.
\bibitem{r78} D. Farenick, R. Tessier, Purity of the embeddings of operator systems into their C*- and injective envelopes (2020), \url{https://arxiv.org/pdf/2006.08501}.
\bibitem{r79} B. Passer, O. M. Shalit, Compressions of compact tuples (2019), \url{https://arxiv.org/pdf/1809.05154}.
\bibitem{r80} D. P. Blecher, C. McClure, Real Non-Commutative Convexity I (2025 v2), \url{https://arxiv.org/pdf/2506.13512v2}.
\bibitem{r81} M. Hamana, Injective envelopes of operator systems, Publ. RIMS Kyoto Univ. 15 (1979) 773--785, \url{https://ems.press/content/serial-article-files/41991}.
\bibitem{r82} T. Fritz, T. Netzer, A. Thom, Spectrahedral containment and operator systems with finite-dimensional realization (2016), \url{https://arxiv.org/pdf/1609.07908}.
\bibitem{r83} W. H. Ng, V. I. Paulsen, The SOH operator system (2015), \url{https://arxiv.org/pdf/1505.00087}.
\bibitem{r84} M. Hartz, M. Lupini, Dilation theory in finite dimensions and matrix convexity (2019), \url{https://arxiv.org/pdf/1910.03549}.
\bibitem{r85} G. Aubrun, K. R. Davidson, A. M\"{u}ller-Hermes, V. I. Paulsen, M. Rahaman, Completely bounded norms of k-positive maps (2024), \url{https://arxiv.org/pdf/2401.12352}.
\bibitem{r86} D. Farenick, R. Maleki, S. Medina Varela, S. Singla, Representations of noncommutative cubes and prisms (2026), \url{https://arxiv.org/pdf/2601.16902}.
\bibitem{r87} T. Fritz, Operator system structures on the unital direct sum of C*-algebras (2010), \url{https://arxiv.org/pdf/1011.1247}.
\bibitem{r88} M. Junge, M. Navascu\'{e}s, C. Palazuelos, D. P\'{e}rez-Garc\'{i}a, V. B. Scholz, R. F. Werner, Connes' embedding problem and Tsirelson's problem (2010), \url{https://arxiv.org/pdf/1008.1142}.
\bibitem{r89} D. Zheng, The operator system generated by Cuntz isometries (2014), \url{https://arxiv.org/pdf/1410.6950}.
\bibitem{r90} V. I. Paulsen, D. Zheng, Tensor products of the operator system generated by the Cuntz isometries (2015), \url{https://arxiv.org/pdf/1507.06958}.
\bibitem{r91} G. de las Cuevas, T. Drescher, T. Netzer, Quantum magic squares: dilations and their limitations (2020 v2), \url{https://arxiv.org/pdf/1912.07332v2}.
\bibitem{r92} G. Hoefer, I. G. Todorov, Quantum hypergraph homomorphisms and non-local games (2022), \url{https://arxiv.org/pdf/2211.04851}.
\bibitem{r93} M. Lupini, L. Man\v{c}inska, V. I. Paulsen, D. E. Roberson, G. Scarpa, S. Severini, I. G. Todorov, A. Winter, Perfect strategies for non-signalling games (2018), \url{https://arxiv.org/pdf/1804.06151}.
\bibitem{r94} A. Chatzinikolaou, G. Hoefer, N. Koutsonikos-Kouloumpis, I. A. Paraskevas, Morita equivalence for quantum graphs (2026), \url{https://arxiv.org/pdf/2604.18065}.
\bibitem{r95} A. Bochniak, P. Kasprzak, P. M. So\l{}tan, Quantum correlations on quantum spaces (2021 v2), \url{https://arxiv.org/pdf/2105.07820v2}.
\bibitem{r96} C. B\'{e}ny, A. Kempf, D. W. Kribs, Quantum error correction on infinite-dimensional Hilbert spaces (2008), \url{https://arxiv.org/pdf/0811.0421}.
\bibitem{r97} G. K. Eleftherakis, E. T. A. Kakariadis, I. G. Todorov, Morita equivalence for operator systems (2021), \url{https://arxiv.org/pdf/2109.12031}.
\bibitem{r98} G. K. Eleftherakis, E. T. A. Kakariadis, I. G. Todorov, Symmetrisations of operator spaces (2025), \url{https://arxiv.org/pdf/2503.15192}.
\bibitem{r99} N. Weaver, Quantum relations (2010), \url{https://arxiv.org/pdf/1005.0354}.
\bibitem{r100} D. Gromada, Some examples of quantum graphs (2022 v3), \url{https://arxiv.org/pdf/2109.13618v3}.
\bibitem{hig8} J. R. Higuchi, Weak Hilbert embeddings of orthomodular posets: finite moments, effect extensions, and Boolean gluing, \url{https://doi.org/10.5281/zenodo.25603537} (version 0.9).
\bibitem{ce} M.-D. Choi and E. G. Effros, Injectivity and operator spaces, J. Functional Analysis 24 (1977), 156--209.
\bibitem{choimd} M.-D. Choi, A Schwarz inequality for positive linear maps on C*-algebras, Illinois J. Math. 18 (1974), 565--574.
\bibitem{arv} W. Arveson, Subalgebras of C*-algebras, Acta Mathematica 123 (1969), 141--224.
\bibitem{stin} W. F. Stinespring, Positive functions on C*-algebras, Proc. Amer. Math. Soc. 6 (1955), 211--216.
\bibitem{choi} M. D. Choi, Completely positive linear maps on complex matrices, Linear Algebra Appl. 10 (1975), 285--290.
\bibitem{HW} J. Harding and Z. Wang, Logical aspects of quantum structures, \url{https://arxiv.org/abs/2108.09819} (Section 5).

\bibitem{Slofstra} W. Slofstra, The set of quantum correlations is not closed, arXiv:1703.08618v2 (2017), \url{https://arxiv.org/pdf/1703.08618v2}.
\bibitem{AL} S. A. Amitsur and J. Levitzki, Minimal identities for algebras, Proc. Amer. Math. Soc. 1 (1950), 449--463, \url{https://doi.org/10.1090/S0002-9939-1950-0036751-9}.
\bibitem{RS} I. Raeburn and A. M. Sinclair, The C*-algebra generated by two projections, Math. Scand. 65 (1989), 278--290. \url{https://doi.org/10.7146/math.scand.a-12283}.
\bibitem{Ki} R. Kiri, Subhomogeneous operator systems and classification of operator systems generated by Lambda-commuting unitaries, \url{https://arxiv.org/abs/2302.04767}, Theorems 4.2, 4.11.
\bibitem{PNA} S. Pironio, M. Navascu\'es and A. Ac\'in, Convergent relaxations of polynomial optimization problems with non-commuting variables, \url{https://arxiv.org/abs/0903.4368}.
\bibitem{BK} S. Burgdorf and I. Klep, The truncated tracial moment problem, J. Operator Theory 68 (2012), \url{https://arxiv.org/abs/1001.3679}.
\bibitem{GJSW} R. Grone, C. R. Johnson, E. M. S\'a and H. Wolkowicz, Positive definite completions of partial Hermitian matrices, Linear Algebra Appl. 58 (1984), 109--124. \url{https://doi.org/10.1016/0024-3795(84)90207-6}.
\bibitem{PV} A. Prakash and A. Varvitsiotis, Correlation matrices, Clifford algebras, and completely positive semidefinite rank, \url{https://arxiv.org/abs/1702.06305}.
\bibitem{spinfix} D. Farenick, F. Huntinghawk, A. Masanika, S. Plosker, Corrigendum to Complete order equivalence of spin unitaries, Linear Algebra Appl. 635 (2022), 201--202. \url{https://doi.org/10.1016/j.laa.2021.11.023}.
\bibitem{hig18} J. R. Higuchi, Sharp measurement data and exact reconstruction of marked generated operator algebras, unpublished research memorandum, v0.1, 25 December 2026. Author manuscript held privately; no public DOI.
\bibitem{hig24} J. R. Higuchi, One interface diagram, three gluing theories: exact graph criteria for binary quantum charts, unpublished research memorandum, v0.1, 25 December 2026. Author manuscript held privately; no public DOI.
\bibitem{MRozawa} M. Musat and M. R\o rdam, Non-closure of quantum correlation matrices and factorizable channels that require infinite dimensional ancilla, with an appendix by N. Ozawa, arXiv:1806.10242v4, Appendix Theorem A.1.\url{https://arxiv.org/pdf/1806.10242v4}
\end{thebibliography}
\end{document}